\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage{microtype,booktabs,longtable,array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks,linkcolor=red,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Modularity at the Two Quadratic Hulek--Verrill Attractors},pdfauthor={Santiago Pineda Montoya}}

\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\St}{\operatorname{St}}
\newcommand{\et}{\mathrm{\acute et}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\KS}{\operatorname{KS}}
\newcommand{\labelshape}[1]{\texttt{#1}}
\newcommand{\Vb}{V_{\flat}}
\newcommand{\HY}{H_Y}
\newcommand{\one}{\mathbf 1}
\newcommand{\Eis}[2]{E_{#1}^{#2}}
\newcommand{\cO}{\mathcal O}
\allowdisplaybreaks[1]
\title{Modularity at the Two Quadratic\\Hulek--Verrill Attractors}
\author{Santiago Pineda Montoya}
\date{}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textit{Date:} December 11, 2026.\par
}
\endgroup

\begin{abstract}
Let \(F=\Q(\sqrt{17})\) and let \(Y_\varphi\) be the smooth quotient, by a free group of order ten, of the symmetric Hulek--Verrill threefold \(X_\varphi\) at either of the two parameters \(\varphi=33\pm8\sqrt{17}\). Dummigan conjectured that the four-dimensional middle étale cohomology of \(Y_\varphi\) over \(F\) is, up to semisimplification, the restriction to \(G_F\) of \(\rho_f\oplus\rho_g(-1)\), where \(f\) and \(g\) are the newforms \(\labelshape{34.4.b.a}\) and \(\labelshape{34.2.b.a}\) of level \(34\) and quadratic nebentypus. Using the rank-four subvariation of Xiao and Wu, we obtain the following strengthening. For every prime \(\ell\), after extending scalars to a field that contains the Hecke eigenvalues, the representation is isomorphic to that direct sum without semisimplification; the two summands come from orthogonal \(G_F\)-stable planes defined over \(\Q_\ell\), and both are absolutely irreducible. The plane of Hodge types \((2,1)+(1,2)\) is identified with \(H^1(C_c)(-1)\) for an explicit elliptic curve \(C_c\) over \(F\), and the cohomology of the cover contains \(H^1(C_c)(-1)\) five times: four times through ten elliptic ruled surfaces and once inside the part invariant under the group. The geometric input is Proposition~5.4.1 of Xiao and Wu, whose construction uses their exact computations C1, C1b and C2. An explicit rational primitive and exact checks for these computations accompany the proof. The modular comparison combines the Faltings--Serre--Livné criterion with an explicit set of Frobenius classes over \(F\), exact point-count formulas for the cover and modular coefficients determined independently of the point counts.
\end{abstract}

\tableofcontents

\section{The quadratic modularity prediction}\label{sec:intro}

The Hulek--Verrill threefolds form a five-parameter family of Calabi--Yau threefolds attached to the root lattice \(A_4\) \cite{HV}. On its symmetric one-parameter subfamily a cyclic group of order ten acts, and Candelas, de la Ossa, Elmi and van Straten found three parameters at which the numerically computed Euler factors of the quotient factor persistently into two quadratic factors \cite{CdOEV}. They called these parameters rank-two attractors. One of them is rational and the other two are conjugate over \(\Q(\sqrt{17})\). Dummigan formulated the modularity statements predicted by these factorizations as two conjectures \cite{Dummigan}. The second of them, Conjecture~1.2 of \cite{Dummigan}, concerns the two quadratic parameters and is the subject of Theorem~\ref{thm:A} below.

\subsection{Setting and conventions}\label{subsec:setting}

We fix the two quadratic parameters, the threefolds and the modular forms, together with the conventions for Galois representations used throughout.

Write \(d=\sqrt{17}\), \(F=\Q(d)\), \(\cO_F=\Z[(1+d)/2]\), and let \(\tau\) be the nontrivial automorphism of \(F\). Put
\[
 \varphi_\pm=33\pm 8d,\qquad
 \varphi_+\varphi_-=1,\qquad
 c_\pm=\varphi_\pm^{-1}=33\mp8d .
\]
The parameter \(c\) always denotes \(\varphi^{-1}\) for the fiber under consideration. The torus of the symmetric Hulek--Verrill threefold has coordinates \(x=[x_1:\cdots:x_5]\), all nonzero and taken modulo common scaling, and the equation of the fiber is
\begin{equation}\label{eq:torus}
 \sigma_+(x)\,\sigma_-(x)=c,\qquad
 \sigma_+(x)=\sum_{j=1}^5 x_j,\quad
 \sigma_-(x)=\sum_{j=1}^5 x_j^{-1}.
\end{equation}
This is the member \(\mathbf a=(1:1:1:1:1:c)\) of the Hulek--Verrill family \(\sigma_+(x)\bigl(\sum_j a_j/x_j\bigr)=a_6\) \cite{HV,Dummigan}. Let \(X_\varphi\) be the small projective resolution of the closure of \eqref{eq:torus} in the toric fourfold of the \(A_4\) Weyl fan, obtained by blowing up ten surfaces through the thirty boundary nodes \cite[Definition~3.18]{HV}. Section~\ref{sec:models} describes this model explicitly. Let \(\varrho\) be the cyclic permutation \((12345)\) of the coordinates and \(\iota\) the inversion \(x_j\mapsto x_j^{-1}\). They commute and generate a cyclic group \(G_{10}\) of order ten, which acts freely on \(X_\varphi\) (Lemma~\ref{lem:action}). Put
\[
 Y_\varphi=X_\varphi/G_{10},\qquad \varpi\colon X_\varphi\to Y_\varphi
\]
for the quotient map. Dummigan writes \(\overline X_{\mathbf a}\) for the cover and \(X_\varphi\) for the quotient \cite[\S1]{Dummigan}; below the quotient is always \(Y_\varphi\).

The two newforms are
\begin{equation}\label{eq:newforms}
 f=\labelshape{34.4.b.a},\qquad g=\labelshape{34.2.b.a},\qquad
 \operatorname{wt}(f)=4,\quad \operatorname{wt}(g)=2,
\end{equation}
in the labels of the LMFDB \cite{LMFDB}. Both have level \(34\) and nebentypus \(\chi(n)=\bigl(\frac{n}{17}\bigr)\), and their coefficient fields are \(\Q(i)\) and \(\Q(\sqrt{-2})\), respectively. Since \(17\equiv1\pmod 4\), the character \(\chi\) is even and cuts out \(F\); in particular \(\chi|_{G_F}=1\). For a prime \(\ell\) fix embeddings of \(\Q(i)\) and \(\Q(\sqrt{-2})\) into \(\overline\Q_\ell\), and let \(L_\ell=\Q_\ell(i,\sqrt{-2})\subset\overline\Q_\ell\).

Frobenius elements are geometric. For a finite place \(v\) of \(F\) write \(\kappa(v)\) for its residue field, \(q_v=\Nm v=\#\kappa(v)\) and \(\Fr_v\) for a geometric Frobenius element. In cohomological normalization \(\Q_\ell(-1)\) is unramified at \(v\nmid\ell\) and \(\Fr_v\) acts on it by \(q_v\). For a newform \(h\in\{f,g\}\) of weight \(k\), let \(\rho_{h,\ell}\colon G_\Q\to\mathrm{GL}_2(L_\ell)\) be its \(\ell\)-adic representation. It is unramified at every prime \(p\nmid34\ell\), and
\begin{equation}\label{eq:heckepoly}
 \det\bigl(1-T\rho_{h,\ell}(\Fr_p)\bigr)=1-a_p(h)T+\chi(p)p^{k-1}T^2 .
\end{equation}
Hodge--Tate weights are normalized so that \(\Q_\ell(-1)\) has weight \(1\); the labeled Hodge--Tate weights of \(H^3\) of a smooth projective variety at an embedding \(F\hookrightarrow\overline\Q_\ell\) are then the integers \(p\) with \(h^{p,3-p}\neq0\), counted with multiplicity.

\subsection{Main results}\label{subsec:results}

There are two main results. Theorem~\ref{thm:A} is Dummigan's Conjecture~1.2 in a stronger form, and Theorem~\ref{thm:B} identifies the plane of Hodge types \((2,1)+(1,2)\) geometrically. The input from Xiao and Wu for both statements consists of (X1)--(X3) below. The construction of (X3) in \cite[\S\S1.2, 5.1 and Proposition~5.4.1]{XW} uses C1, C1b and C2. The companion archive checks their Laurent and operator identities, and Section~\ref{subsec:independent-C1} gives a separate certificate for C1.

\begin{mainthm}\label{thm:A}
For both \(\varphi=\varphi_\pm\) and every prime \(\ell\) there is an isomorphism of \(G_F\)-representations
\[
 H^3_{\et}(Y_{\varphi,\overline F},\Q_\ell)\otimes_{\Q_\ell}L_\ell
 \simeq
 \bigl(\rho_{f,\ell}|_{G_F}\bigr)\oplus
 \bigl(\rho_{g,\ell}|_{G_F}(-1)\bigr).
\]
The two summands come from orthogonal \(G_F\)-stable planes defined over \(\Q_\ell\). They are absolutely irreducible and have labeled Hodge--Tate weights \(\{0,3\}\) and \(\{1,2\}\) at each embedding \(F\hookrightarrow\overline\Q_\ell\). In particular Conjecture~\textup{1.2} of \cite{Dummigan} holds.
\end{mainthm}

\emph{Comparison.} Candelas, de la Ossa, Elmi and van Straten found the parameters \(\varphi_\pm\) from persistent factorizations of numerically computed Euler factors and matched the factors with \(f\) and \(g\) \cite[\S\S1 and 4]{CdOEV}. Dummigan stated the resulting prediction for the semisimplification as Conjecture~1.2 of \cite{Dummigan}. Theorem~\ref{thm:A} proves that conjecture and strengthens it in three respects. The isomorphism holds without semisimplification, it is realized by an orthogonal splitting over \(\Q_\ell\) itself, and each summand is absolutely irreducible. Xiao and Wu proved that the rational Hodge structure \(H^3(Y_\varphi)\) splits into two planes at both quadratic parameters \cite[Proposition~6.3.1]{XW}, and asked whether the two planes have automorphic realizations over \(F\) \cite[\S15]{XW}. Theorem~\ref{thm:A} identifies their Galois representations. Quadratic base change for \(\mathrm{GL}_2\) takes the automorphic representations of \(f\) and \(g\) to \(F\) with the corresponding restricted unramified parameters \cite[Chapters~2 and~11]{Langlands}. The second factor has the Tate twist in Theorem~\ref{thm:A}. Gaiur, Golyshev, Kerr and Pichon-Pharabod also prove the Hodge splitting at both parameters for AESZ~34 \cite[Corollary~4.1]{GGKP}. At the rational attractor \(\varphi=-1/7\), Xiao and Wu obtain the modular splitting in Dummigan's Conjecture~1.1 \cite[Theorem~2.1.1, \S8.7 and Appendix~D]{XW}.

\begin{mainthm}\label{thm:B}
Let \(\varphi\in\{\varphi_\pm\}\) and \(c=\varphi^{-1}\), and let \(C_c\) be the elliptic curve over \(F\) given by
\begin{equation}\label{eq:ellcurve}
 C_c\colon\quad y^2=x\left(x^2+b_c\,x+c\right),\qquad b_c=\frac{c^2-6c-3}{4}=15c-1 .
\end{equation}
For every prime \(\ell\), the plane of weights \(\{1,2\}\) in Theorem~\textup{\ref{thm:A}} is isomorphic over \(\Q_\ell\) to \(H^1_{\et}(C_{c,\overline F},\Q_\ell)(-1)\). The full cover satisfies
\[
 H^3_{\et}(X_{\varphi,\overline F},\Q_\ell)
   \simeq U_{\ell,\varphi}\oplus H^1_{\et}(C_{c,\overline F},\Q_\ell)(-1)^{\oplus 5},
\]
where \(U_{\ell,\varphi}\) is the plane of weights \(\{0,3\}\) in Theorem~\textup{\ref{thm:A}}. Four of the five copies are spanned by the Gysin images of ten elliptic ruled surfaces and are killed by the projection to the quotient, and the fifth lies in \(\varpi^*H^3_{\et}(Y_{\varphi,\overline F},\Q_\ell)\).
\end{mainthm}

\emph{Comparison.} Hulek and Verrill showed that, for the parameters \((1:1:1:1:1:t)\) with \(t\neq0,1,9\), the Gysin images of ten elliptic ruled surfaces span a subspace of rank eight in \(H^3\) of the cover \cite[Lemmas~5.8--5.10 and Corollary~5.11(i)]{HV}. Dummigan observed that at \(\varphi_\pm\) the corresponding curves are the conjugate \(\Q\)-curves \(C_{c_\pm}\), whose \(\ell\)-adic representations are restrictions of \(\rho_{g,\ell}\), so that \(L(\rho_g|_{G_F},s-1)^4\) divides the \(L\)-function of the cover \cite[Remark~4.8]{Dummigan}. The models of \(C_{33-8d}\) and \(C_{33+8d}\) agree over \(F\) with curves \labelshape{2.2.17.1-4.1-a9} and \labelshape{2.2.17.1-4.1-a11}, respectively \cite{LMFDB}. The changes of variables are checked in the companion archive. Theorem~\ref{thm:B} identifies the span of the ruled surfaces with the kernel of the projection to the quotient and finds a fifth copy of \(H^1(C_c)(-1)\). That copy lies in the part invariant under \(G_{10}\), is not contained in the span of the ruled surfaces, and is the copy that survives in \(Y_\varphi\). The identification of the elliptic representation with \(\rho_g|_{G_F}\), which in \cite[Remark~4.8]{Dummigan} rests on the LMFDB entry of the curve, is proved below by an independent Livné comparison (Proposition~\ref{prop:livne}).

Corollary~\ref{cor:euler} records the resulting Euler factors of \(H^3(Y_\varphi)\) at all places of \(F\) not dividing \(34\); they do not depend on the sign of \(\varphi\).

\subsection{Method of proof}\label{subsec:method}

Figure~\ref{fig:dependencies} shows which results enter each step and on which results the two theorems rest. The proof has five steps, described below in the order of the sections.

\emph{Step 1: integral models} (Section~\ref{sec:models}). Lemma~\ref{lem:model} constructs a smooth projective model of \(X_\varphi\) over \(\cO_F[\frac12]\) from explicit charts of the toric closure; its only singularities before resolution are thirty split nodes on the boundary. Lemma~\ref{lem:action} extends the action of \(\mathfrak S_5\times\langle\iota\rangle\) to the model, proves that \(G_{10}\) acts freely in characteristic zero and that \(\iota\) acts freely in every odd fiber. Lemma~\ref{lem:S5} describes \(H^3(X_\varphi)\) as a representation of \(\mathfrak S_5\) and identifies \(\varpi^*H^3(Y_\varphi)\) with its sign-isotypic part \(\HY\). Lemma~\ref{lem:tate} gives the Lefschetz formula for the point counts.

\emph{Step 2: Galois-stable planes} (Section~\ref{sec:planes}). Xiao and Wu construct a rank-four subvariation \(W\) of the \(\mathfrak S_4\)-sign part \(V\) of \(R^3\) on a curve \(\Xi\) in the two-parameter Hulek--Verrill family that passes through both quadratic fibers. Following \cite[\S7.2]{XW}, Lemma~\ref{lem:normal} and Proposition~\ref{prop:descent} recall why \(W\) and its orthogonal complement \(D\) descend to arithmetic local systems over \(\Q\) for every \(\ell\). Proposition~\ref{prop:planes} specializes them to the \(F\)-points \(\xi_\pm\) of \(\Xi\) and produces the orthogonal decomposition \(\HY=U\oplus U^\perp\) into \(G_F\)-stable planes, with \(U^\perp=e_5D_\xi\).

\emph{Step 3: the elliptic plane} (Section~\ref{sec:elliptic}). Proposition~\ref{prop:projection} shows that the second projection \(1-e_5\) maps \(D_\xi\) isomorphically onto the plane \(\Vb\) of \(\mathfrak S_4\)-sign classes outside \(\HY\). Proposition~\ref{prop:gysin} uses the intersection numbers of Hulek and Verrill to show that the ruled surfaces span \(\ker e_5\simeq H^1(C_c)(-1)^{\oplus4}\). Since \(\Vb\subset\ker e_5\), Lemma~\ref{lem:characters} gives \(U^\perp\simeq D_\xi\simeq\Vb\simeq H^1(C_c)(-1)\), which is Theorem~\ref{thm:B}; Corollary~\ref{cor:HT} records irreducibility and Hodge--Tate weights.

\emph{Step 4: residual and exact traces} (Sections~\ref{sec:livne}--\ref{sec:forms}). The test field of the Livné criterion is the multiquadratic field \(F_S\) of Lemma~\ref{lem:kummer}. Proposition~\ref{prop:residual-geom} shows that all geometric traces are even, using a free involution on the reductions and the rational \(2\)-torsion of \(C_c\). Propositions~\ref{prop:torus}--\ref{prop:trace} give exact formulas for the traces of Frobenius on \(U\) and on \(H^1(C_c)\) in terms of a cubic character sum. Lemma~\ref{lem:sturm} and Propositions~\ref{prop:residual-mod}--\ref{prop:exact} prove the residual congruences of \(f\) and \(g\) and express the Hecke eigenvalues through Eisenstein series, independently of the point counts.

\emph{Step 5: comparison} (Sections~\ref{sec:comparison}--\ref{sec:euler}). Proposition~\ref{prop:livne} applies the Livné criterion at \(\ell=2\) with one Frobenius class for each of the \(32\) elements of \(\Gal(F_S/F)\). Lemma~\ref{lem:compat} shows that the traces on \(U\) are rational and independent of \(\ell\), and Proposition~\ref{prop:allell} transports both isomorphisms to every \(\ell\) and to the conjugate fiber. Theorem~\ref{thm:A} follows, and Corollary~\ref{cor:euler} gives the Euler factors.

\begin{figure}[p]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  res/.style={draw,rectangle,align=center,font=\scriptsize,inner sep=1.5pt,text width=2.60cm,minimum width=2.80cm,minimum height=1.40cm},
  thm/.style={res,line width=1.1pt},
  ext/.style={res,dashed},
  dep/.style={-{Stealth[length=1.6mm,width=1.2mm]},line width=0.45pt}]
\node[ext] (HV) at (10.844,18.704) {\cite{HV}: small\\ resolution, Lemmas\\ 5.8, 5.10, Prop.~6.1};
\node[ext] (XW) at (4.544,15.106) {\cite{XW}: rank-four\\ variation on $\Xi$;\\ (X1)--(X3)};
\node[ext] (DF) at (1.393,7.906) {\cite{Deligne,Scholze,Serre}:\\ purity, de Rham,\\ local algebraicity};
\node[ext] (MF) at (7.694,4.304) {\cite{CdOEV,LMFDB}: initial\\ $Q$-expansions;\\ Sturm \cite{Sturm}};
\node[ext] (LI) at (13.995,0.706) {\cite[Thm.~4.3]{Livne}:\\ Livn\'e\textquotesingle s\\ criterion};
\node[res] (L21) at (13.995,16.905) {Lemma~\ref{lem:model}:\\ smooth model\\ over $\mathcal O_F[\frac12]$};
\node[res] (L22) at (7.694,15.106) {Lemma~\ref{lem:action}:\\ $G_{10}$ acts freely;\\ $\iota$ free mod $v$};
\node[res] (L23) at (4.544,11.504) {Lemma~\ref{lem:S5}:\\ $\mathfrak S_5$-structure,\\ $H_Y=\varpi^*H^3(Y_\varphi)$};
\node[res] (L24) at (10.844,13.303) {Lemma~\ref{lem:tate}:\\ Tate classes,\\ Lefschetz formula};
\node[res] (L31) at (1.393,16.905) {Lemma~\ref{lem:normal}:\\ stable summands\\ under normal subgroups};
\node[res] (P32) at (1.393,15.106) {Prop.~\ref{prop:descent}:\\ descent \cite[\S7.2]{XW}\\ and specialization};
\node[res] (P33) at (1.393,9.705) {Prop.~\ref{prop:planes}:\\ planes $U,U^\perp$;\\ $U^\perp=e_5D_\xi$};
\node[res] (P41) at (4.544,9.705) {Prop.~\ref{prop:projection}:\\ $(1-e_5)\colon D_\xi\simeq V_\flat$};
\node[res] (L42) at (4.544,7.906) {Lemma~\ref{lem:characters}:\\ odd-weight planes\\ are irreducible};
\node[res] (P43) at (7.694,9.705) {Prop.~\ref{prop:gysin}:\\ $\ker e_5\simeq\rho_C^{\oplus4}$};
\node[thm] (B) at (7.694,7.906) {Theorem~\ref{thm:B}:\\ $U^\perp\simeq H^1(C_c)(-1)$};
\node[res] (C44) at (1.393,2.505) {Cor.~\ref{cor:HT}:\\ irreducibility,\\ Hodge--Tate weights};
\node[res] (L51) at (13.995,2.505) {Lemma~\ref{lem:kummer}:\\ Kummer basis\\ of $F_S/F$};
\node[res] (P52) at (10.844,7.906) {Prop.~\ref{prop:residual-geom}:\\ even geometric\\ traces};
\node[res] (P6) at (13.995,13.303) {Props.~\ref{prop:torus}--\ref{prop:trace}:\\ point counts,\\ exact traces};
\node[res] (P7) at (7.694,2.505) {Lemma~\ref{lem:sturm},\\ Props.~\ref{prop:residual-mod}--\ref{prop:exact}$^{\ast}$:\\ modular coefficients};
\node[res] (L81) at (13.995,4.304) {Lemma~\ref{lem:compat}:\\ rational traces\\ independent of $\ell$};
\node[res] (P82) at (10.844,0.706) {Prop.~\ref{prop:livne}$^{\ast}$:\\ comparison\\ at $\ell=2$};
\node[res] (P83) at (7.694,0.706) {Prop.~\ref{prop:allell}:\\ every $\ell$,\\ both fibers};
\node[thm] (A) at (4.544,0.706) {Theorem~\ref{thm:A}:\\ Dummigan\textquotesingle s\\ Conjecture 1.2};
\node[res] (C92) at (1.393,0.706) {Cor.~\ref{cor:euler}:\\ Euler factors};
\draw[dep] (12.081,17.998) .. controls (12.198,17.931) and (12.318,17.863) .. (12.437,17.794) -- (12.752,17.615); % HV -> L21
\draw[dep] (10.844,17.998) .. controls (10.844,17.072) and (10.844,15.440) .. (10.844,14.364) -- (10.844,14.010); % HV -> L24
\draw[dep] (10.597,17.998) .. controls (10.045,16.421) and (8.710,12.608) .. (8.061,10.753) -- (7.945,10.420); % HV -> P43
\draw[dep] (4.544,14.394) .. controls (4.544,13.877) and (4.544,13.166) .. (4.544,12.579) -- (4.544,12.214); % XW -> L23
\draw[dep] (3.144,15.106) .. controls (3.140,15.106) and (3.136,15.106) .. (3.133,15.106) -- (2.787,15.106); % XW -> P32
\draw[dep] (4.132,14.400) .. controls (3.585,13.462) and (2.615,11.798) .. (1.988,10.724) -- (1.805,10.411); % XW -> P33
\draw[dep] (2.794,7.906) .. controls (2.797,7.906) and (2.801,7.906) .. (2.805,7.906) -- (3.150,7.906); % DF -> L42
\draw[dep] (1.393,7.199) .. controls (1.393,6.274) and (1.393,4.641) .. (1.393,3.566) -- (1.393,3.211); % DF -> C44
\draw[dep] (7.694,3.593) .. controls (7.694,3.585) and (7.694,3.577) .. (7.694,3.569) -- (7.694,3.211); % MF -> P7
\draw[dep] (12.595,0.706) .. controls (12.591,0.706) and (12.587,0.706) .. (12.584,0.706) -- (12.238,0.706); % LI -> P82
\draw[dep] (12.596,16.506) .. controls (11.662,16.239) and (10.427,15.886) .. (9.430,15.602) -- (9.089,15.504); % L21 -> L22
\draw[dep] (13.372,16.194) .. controls (12.898,15.651) and (12.238,14.897) .. (11.712,14.295) -- (11.466,14.013); % L21 -> L24
\draw[dep] (13.995,16.194) .. controls (13.995,15.676) and (13.995,14.965) .. (13.995,14.378) -- (13.995,14.013); % L21 -> P6
\draw[dep] (7.072,14.394) .. controls (6.597,13.852) and (5.938,13.098) .. (5.411,12.496) -- (5.165,12.214); % L22 -> L23
\draw[dep] (8.008,14.389) .. controls (8.567,13.112) and (9.738,10.436) .. (10.386,8.952) -- (10.532,8.619); % L22 -> P52
\draw[dep] (3.308,10.798) .. controls (3.191,10.731) and (3.071,10.663) .. (2.951,10.594) -- (2.636,10.415); % L23 -> P33
\draw[dep] (4.544,10.793) .. controls (4.544,10.785) and (4.544,10.777) .. (4.544,10.769) -- (4.544,10.411); % L23 -> P41
\draw[dep] (5.780,10.798) .. controls (5.897,10.731) and (6.017,10.663) .. (6.137,10.594) -- (6.451,10.415); % L23 -> P43
\draw[dep] (5.850,10.795) .. controls (5.928,10.712) and (5.997,10.622) .. (6.050,10.523) .. controls (6.223,10.204) and (6.050,9.250) .. (6.050,8.886) .. controls (6.050,8.087) and (6.143,7.881) .. (6.050,7.087) .. controls (5.828,5.178) and (5.244,3.011) .. (4.872,1.757) -- (4.768,1.414); % L23 -> A
\draw[dep] (10.844,12.598) .. controls (10.844,11.672) and (10.844,10.041) .. (10.844,8.966) -- (10.844,8.612); % L24 -> P52
\draw[dep] (12.245,13.303) .. controls (12.248,13.303) and (12.252,13.303) .. (12.255,13.303) -- (12.601,13.303); % L24 -> P6
\draw[dep] (11.092,12.597) .. controls (11.643,11.020) and (12.978,7.207) .. (13.628,5.352) -- (13.744,5.019); % L24 -> L81
\draw[dep] (1.393,16.194) .. controls (1.393,16.186) and (1.393,16.178) .. (1.393,16.170) -- (1.393,15.812); % L31 -> P32
\draw[dep] (1.393,14.400) .. controls (1.393,13.474) and (1.393,11.841) .. (1.393,10.766) -- (1.393,10.411); % P32 -> P33
\draw[dep] (2.794,9.705) .. controls (2.797,9.705) and (2.801,9.705) .. (2.805,9.705) -- (3.150,9.705); % P33 -> P41
\draw[dep] (2.700,8.996) .. controls (2.778,8.913) and (2.846,8.823) .. (2.900,8.724) .. controls (3.381,7.836) and (2.419,5.072) .. (1.821,3.545) -- (1.688,3.212); % P33 -> C44
\draw[dep] (2.691,8.991) .. controls (2.771,8.909) and (2.842,8.821) .. (2.900,8.724) .. controls (3.087,8.411) and (2.980,7.448) .. (3.037,7.087) .. controls (3.340,5.189) and (3.898,3.019) .. (4.244,1.761) -- (4.340,1.416); % P33 -> A
\draw[dep] (5.780,8.999) .. controls (5.897,8.932) and (6.017,8.864) .. (6.137,8.795) -- (6.451,8.616); % P41 -> B
\draw[dep] (5.944,7.906) .. controls (5.947,7.906) and (5.951,7.906) .. (5.955,7.906) -- (6.300,7.906); % L42 -> B
\draw[dep] (4.132,7.199) .. controls (3.585,6.261) and (2.615,4.598) .. (1.988,3.524) -- (1.805,3.211); % L42 -> C44
\draw[dep] (7.694,8.994) .. controls (7.694,8.986) and (7.694,8.978) .. (7.694,8.970) -- (7.694,8.612); % P43 -> B
\draw[dep] (6.870,7.199) .. controls (5.748,6.237) and (3.735,4.512) .. (2.487,3.442) -- (2.217,3.211); % B -> C44
\draw[dep] (9.094,7.906) .. controls (9.098,7.906) and (9.102,7.906) .. (9.105,7.906) -- (9.451,7.906); % B -> P52
\draw[dep] (8.939,7.194) .. controls (9.944,6.620) and (11.364,5.808) .. (12.444,5.191) -- (12.753,5.014); % B -> L81
\draw[dep] (7.276,7.199) .. controls (6.957,6.645) and (6.517,5.848) .. (6.188,5.122) .. controls (5.677,3.998) and (5.197,2.664) .. (4.889,1.758) -- (4.776,1.422); % B -> A
\draw[dep] (2.793,2.222) .. controls (3.746,2.040) and (5.038,1.815) .. (6.188,1.686) .. controls (6.854,1.612) and (8.552,1.695) .. (9.200,1.524) .. controls (9.204,1.523) and (9.207,1.522) .. (9.211,1.521) -- (9.544,1.412); % C44 -> P82
\draw[dep] (2.629,1.799) .. controls (2.747,1.732) and (2.867,1.663) .. (2.986,1.595) -- (3.301,1.415); % C44 -> A
\draw[dep] (12.759,1.799) .. controls (12.641,1.732) and (12.521,1.663) .. (12.402,1.595) -- (12.087,1.415); % L51 -> P82
\draw[dep] (10.844,7.189) .. controls (10.844,5.919) and (10.844,3.269) .. (10.844,1.780) -- (10.844,1.419); % P52 -> P82
\draw[dep] (13.816,12.590) .. controls (13.289,10.481) and (11.735,4.266) .. (11.110,1.766) -- (11.021,1.411); % P6 -> P82
\draw[dep] (8.930,1.799) .. controls (9.047,1.732) and (9.167,1.663) .. (9.287,1.595) -- (9.602,1.415); % P7 -> P82
\draw[dep] (12.750,3.593) .. controls (11.745,3.019) and (10.324,2.208) .. (9.245,1.591) -- (8.936,1.415); % L81 -> P83
\draw[dep] (9.444,0.706) .. controls (9.441,0.706) and (9.437,0.706) .. (9.433,0.706) -- (9.088,0.706); % P82 -> P83
\draw[dep] (6.294,0.706) .. controls (6.290,0.706) and (6.286,0.706) .. (6.283,0.706) -- (5.938,0.706); % P83 -> A
\draw[dep] (3.144,0.706) .. controls (3.140,0.706) and (3.136,0.706) .. (3.133,0.706) -- (2.787,0.706); % A -> C92
\end{tikzpicture}
\caption{Dependencies among the results. An arrow from one box to another means that results of the first box are used in the proofs of the second. Thick frames mark the two main theorems, dashed frames mark results quoted from the literature, and an asterisk marks the results whose proofs use the certified computations of Appendices~\ref{app:data} and~\ref{app:modular}. An arrow that follows from two others through an intermediate box is omitted unless it ends at a main theorem. Not drawn are standard facts used throughout: the comparison of Betti and étale cohomology, smooth and proper base change, the Chebotarev density theorem and the Brauer--Nesbitt theorem.}\label{fig:dependencies}
\end{figure}

\subsection{Status of the inputs and of the computations}\label{subsec:status}

The statements used in the proofs are of three kinds, and the text keeps them apart.

\emph{Results of other authors.} From Hulek and Verrill \cite{HV} the proofs use the small resolution \cite[Definition~3.18 and Lemma~3.16]{HV}, the Hodge numbers \(h^{1,1}=45\) and \(h^{2,1}=5\) of the small resolution \cite[\S3.2.5 and Proposition~4.8]{HV}, the intersection numbers of the elliptic ruled surfaces \cite[Lemmas~5.8 and~5.10]{HV} and the Frobenius action on the second cohomology of the large resolution \cite[Proposition~6.1]{HV}. From Xiao and Wu \cite{XW} they use the three statements (X1)--(X3) of Sections~\ref{subsec:quotient} and~\ref{subsec:specialcurve}: the family over the curve \(\Xi\), the equivariant Kodaira--Spencer isomorphism and the rank-four subvariation \(W\) with absolutely irreducible monodromy, whose construction rests on the computations C1, C1b and C2 of \cite[\S5.1]{XW}. The comparison at \(\ell=2\) uses the criterion of Livné \cite[Theorem~4.3]{Livne}, and the modular side uses Sturm's bound \cite{Sturm} and the initial \(Q\)-expansions of \(f\) and \(g\) \cite[(1.14)--(1.15)]{CdOEV}, which agree with the LMFDB \cite{LMFDB}. Standard results used without further comment are the purity theorem \cite{Deligne}, the Hodge--Tate comparison \cite{Faltings} and the de Rham comparison \cite[Corollary~1.8]{Scholze}, the local algebraicity of Hodge--Tate characters \cite[Chapter~III]{Serre}, the comparison of Betti and étale cohomology, smooth and proper base change, the Chebotarev density theorem and the Brauer--Nesbitt theorem.

\emph{Proofs given in full.} Everything else is proved below. This includes the smoothness of the integral model and the count of its nodes, the freeness of the group actions, a proof of the descent argument of \cite[\S7.2]{XW}, its application at both quadratic points, the identification of the elliptic plane, the Kummer basis of the test field, all point-count formulas, the residual congruences and the transport of the comparison to every \(\ell\) and to both fibers.

\emph{Computations.} The modular comparison uses two exact computations. The first evaluates the trace formulas of Section~\ref{sec:counts} and the modular coefficients of Section~\ref{sec:forms} at the \(32\) rows of Appendix~\ref{app:data}, with integer arithmetic. The second solves the \(19\times16\) linear systems of Appendix~\ref{app:modular} over \(\Q\). The companion archive \cite{Zenodo} contains programs, in the Python standard library and C++17, that regenerate both computations; separate programs using SymPy check the geometric input in \cite[\S5.1]{XW}. It also contains independent controls: a chart-by-chart enumeration of the nodal closure over small fields, a direct enumeration of the four-dimensional torus at \(p=13\) and \(p=19\), the binary rank of the non-cubic test and point counts at the inert primes \(3,5,7\). Appendix~\ref{app:inputs} describes the archive.

\subsection{Notation}\label{subsec:notation}

Table~\ref{tab:notation} lists the symbols used in more than one section, with the place where each is defined. A symbol not listed there is local to the proof or paragraph in which it appears.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{3.6cm}p{8.6cm}l@{}}\toprule
Symbol & Meaning & Defined in\\\midrule
\(d,F,\cO_F,\tau\) & \(\sqrt{17}\), \(\Q(d)\), its ring of integers, the generator of \(\Gal(F/\Q)\) & \S\ref{subsec:setting}\\
\(\varphi_\pm,\ c_\pm,\ c\) & quadratic attractors, \(c=\varphi^{-1}\) & \S\ref{subsec:setting}\\
\(\sigma_\pm(x)\) & \(\sum_jx_j\) and \(\sum_jx_j^{-1}\) & \eqref{eq:torus}\\
\(X_\varphi,\ Y_\varphi,\ \varpi\) & small resolution, quotient by \(G_{10}\), quotient map & \S\ref{subsec:setting}\\
\(\mathcal X,\ \overline{\mathcal X}\) & smooth and nodal models over \(\cO_F[\frac12]\) & Lemma~\ref{lem:model}\\
\(G_{10},\ \varrho,\ \iota\) & group of order ten, five-cycle, inversion & \S\ref{subsec:setting}\\
\(\mathfrak S_4,\mathfrak S_5,\ e_4,e_5\) & symmetric groups and their sign idempotents & \S\ref{subsec:quotient}\\
\(V,\ \HY,\ \Vb\) & \(e_4H^3(X_\varphi)\), \(e_5H^3(X_\varphi)\), \((1-e_5)V\) & \eqref{eq:VHT}\\
\(\Xi,\ \Xi^\circ,\ \xi_\pm\) & curve of Xiao and Wu, its smooth open, the quadratic points & \S\ref{subsec:specialcurve}\\
\(W,\ D\) & rank-four subvariation and its orthogonal complement & (X3)\\
\(U,\ U^\perp\) & the planes \(\HY\cap W_\xi\) and its complement in \(\HY\) & \eqref{eq:planes}\\
\(C_c,\ b_c,\ \rho_C\) & elliptic curve, its coefficient, \(H^1(C_c)(-1)\) & \eqref{eq:ellcurve}, \S\ref{subsec:ruled}\\
\(S_{ij},\ \gamma_{ij}\) & elliptic ruled surfaces and their Gysin maps & \S\ref{subsec:ruled}\\
\(f,g,\chi,L_\ell,\rho_{h,\ell}\) & newforms, nebentypus, coefficient field, Galois representations & \S\ref{subsec:setting}\\
\(\kappa(v),\ q_v,\ \Fr_v\) & residue field, its size, geometric Frobenius & \S\ref{subsec:setting}\\
\(a_v(X),a_v(U),a_v(C)\) & traces of \(\Fr_v\) on \(H^3(X_\varphi)\), \(U\), \(H^1(C_c)\) & \S\ref{subsec:residual-geom}\\
\(S,\ F_S\) & ramification set, maximal multiquadratic extension & \S\ref{subsec:criterion}\\
\(\lambda_q,\ \Sigma_q(c)\) & quadratic character of \(\F_q\), cubic character sum & \eqref{eq:sp}\\
\(N^\times_k,\ N^0_k\) & numbers of block tuples & \S\ref{subsec:boundary}\\
\(Q,\ E_2,\ E_2^{(m)}\) & \(e^{2\pi iz}\), weight-two Eisenstein series & \S\ref{subsec:eisenstein}\\
\(\Eis{k}{\one,\chi},\ \Eis{k}{\chi,\one}\) & Eisenstein series with character & \S\ref{subsec:eisenstein}\\
\(f^+,\ g^+\) & real projections of \(f\) and \(g\) & \S\ref{subsec:exact}\\\bottomrule
\end{tabular}
\caption{Notation used across sections.}\label{tab:notation}
\end{table}

\section{The compact models and their reductions}\label{sec:models}

We construct the integral model of the cover, extend the group actions to it and record the cohomological facts used later: the representation of \(\mathfrak S_5\) on \(H^3\), the identification of the cohomology of the quotient and the Lefschetz formula for point counts.

\subsection{Fan charts and the small resolution}\label{subsec:charts}

The toric fourfold is described by explicit affine charts, one for each ordering of the five coordinates, and the closure of \eqref{eq:torus} is given in each chart by a single equation.

The character lattice of the four-dimensional torus is \(M=\{a\in\Z^5:\sum_ia_i=0\}\), and its cocharacter space is \(N_\R=\R^5/\R(1,\dots,1)\). The \(A_4\) Weyl fan has one maximal cone for each permutation \(w\in\mathfrak S_5\), namely \(\{u:u_{w(1)}\le\cdots\le u_{w(5)}\}\). For \(w=\mathrm{id}\) the dual cone is generated by the simple roots \(e_{j+1}-e_j\), \(1\le j\le4\), which form a \(\Z\)-basis of \(M\). The corresponding affine chart is therefore \(\mathbb A^4\) with coordinates \(t_1,\dots,t_4\), defined on the torus by
\[
 x_{j+1}=t_j x_j,\qquad 1\le j\le4 .
\]
The other charts are obtained by permuting the indices. The coordinate \(t_j\) vanishes exactly on the boundary divisor of the ray spanned by the image of \(e_{j+1}+\cdots+e_5\). The torus orbits of the chart correspond to the subsets \(Z\subseteq\{1,\dots,4\}\) of vanishing coordinates. Cutting the sequence \(1,2,\dots,5\) after each \(j\in Z\) gives an ordered set partition \((I_0|I_1|\cdots|I_\nu)\) with \(\nu=\#Z\), and the orbit \(O(I_0|\cdots|I_\nu)\) is the product of the projective tori \(\mathbb G_m^{I_i}/\mathbb G_m\). Every orbit of the toric fourfold arises in this way, from every chart whose ordering refines its ordered partition. Put
\begin{align*}
 A&=1+t_1+t_1t_2+t_1t_2t_3+t_1t_2t_3t_4,\\
 B&=1+t_4+t_3t_4+t_2t_3t_4+t_1t_2t_3t_4,\qquad
 P=t_1t_2t_3t_4 .
\end{align*}
On the torus \(A=\sigma_+(x)/x_1\), \(B=x_5\sigma_-(x)\) and \(P=x_5/x_1\), so \eqref{eq:torus} is equivalent to
\begin{equation}\label{eq:chart}
 \Phi:=AB-cP=0 .
\end{equation}
Restricting \(\Phi\) to \(t_j=0\) gives \(AB|_{t_j=0}\), a polynomial with constant term \(1\), so no coordinate \(t_j\) divides \(\Phi\). Hence \(V(\Phi)\) has no irreducible component contained in the boundary of the chart, and it is the closure of the torus hypersurface in the chart. On the orbit \(O(I_0|\cdots|I_\nu)\) with \(\nu\ge1\) one has \(P=0\), \(A\) equals the sum of the coordinates of the first block divided by its first coordinate, and \(B\) equals the sum of the inverse coordinates of the last block multiplied by its last coordinate.

\begin{lem}\label{lem:model}
Let \(R\) be a discrete valuation ring with residue characteristic different from \(2\), and let \(c\in R\) be such that \(c,c-1,c-9,c-25\) are units of \(R\). The symmetric small resolution \(X_\varphi\) extends to a smooth projective \(R\)-scheme. The special fiber of the toric closure has exactly \(30\) singular points, all on its boundary. Each is a split ordinary double point and the small resolution replaces it by one rational projective line.
\end{lem}

\begin{proof}
Let \(\overline{\mathcal X}\) be the closure of the torus hypersurface \eqref{eq:torus} in the toric \(R\)-scheme of the \(A_4\) Weyl fan. In each chart it is \(V(\Phi)\subset\mathbb A^4_R\). Since \(\Phi\) has constant term \(1\), it is not divisible by a uniformizer of \(R\), so \(V(\Phi)\) is flat over \(R\) and coincides with the closure of its generic fiber. The proof has five steps.

\emph{Step 1: the torus is smooth.} Let \(k\) be the residue field or the fraction field of \(R\). On the quotient torus the derivations \(x_j\partial/\partial x_j\) span the tangent space, and they satisfy one relation, their sum, which annihilates functions homogeneous of degree zero. For \(\Phi_0=\sigma_+\sigma_--c\) one has
\[
 x_j\frac{\partial\Phi_0}{\partial x_j}=x_j\sigma_--\frac{\sigma_+}{x_j}.
\]
At a point with \(\Phi_0=0\) both \(\sigma_\pm\) are nonzero, because \(c\) is a unit. If all these derivatives vanish, then \(x_j^2=\sigma_+/\sigma_-\) for every \(j\). Since \(\operatorname{char}k\ne2\), this gives \(x_j=\varepsilon_j\lambda\) with signs \(\varepsilon_j\in\{\pm1\}\) and \(\lambda^2=\sigma_+/\sigma_-\). Then \(\sigma_+=\lambda s\) and \(\sigma_-=s/\lambda\) with \(s=\sum_j\varepsilon_j\in\{\pm1,\pm3,\pm5\}\), so \(c=\sigma_+\sigma_-=s^2\in\{1,9,25\}\) in \(k\). This contradicts the hypothesis, and the torus part of every fiber is smooth.

\emph{Step 2: the boundary away from double zeros.} By symmetry it suffices to treat a boundary point of the chart of the identity ordering. Let \(Z\ne\emptyset\) be the set of vanishing coordinates, \(j_0=\min Z\) and \(j_1=\max Z\). The first block is \(\{1,\dots,j_0\}\) and the last block is \(\{j_1+1,\dots,5\}\). Write
\[
 A^{(0)}=1+t_1+\cdots+t_1\cdots t_{j_0-1},\qquad
 B^{(1)}=1+t_4+\cdots+t_{j_1+1}\cdots t_4 ,
\]
so that \(A-A^{(0)}\in(t_{j_0})\) and \(B-B^{(1)}\in(t_{j_1})\). At the point the partial derivatives of \(A\) with respect to \(t_1,\dots,t_{j_0-1}\) are those of \(A^{(0)}\), and the partial derivatives of \(B\) with respect to \(t_{j_1+1},\dots,t_4\) are those of \(B^{(1)}\). The differential \(dP=\sum_j\bigl(\prod_{i\ne j}t_i\bigr)dt_j\) vanishes if \(\#Z\ge2\) and equals \(\bigl(\prod_{i\ne j_0}t_i\bigr)dt_{j_0}\) if \(Z=\{j_0\}\); in both cases it has no component along \(dt_1,\dots,dt_{j_0-1}\) or \(dt_{j_1+1},\dots,dt_4\).

We claim that \(A^{(0)}\) vanishes transversely within its block whenever it vanishes. A block of size \(1\) gives \(A^{(0)}=1\). For a block of size \(k\ge2\) put \(u_i=t_1\cdots t_{i-1}\) for \(2\le i\le k\). The map \((t_1,\dots,t_{k-1})\mapsto(u_2,\dots,u_k)\) is an isomorphism of tori with inverse \(t_i=u_{i+1}/u_i\) (with \(u_1=1\)), and \(A^{(0)}=1+u_2+\cdots+u_k\) has nonzero differential in the coordinates \(u_i\). Hence its differential in \(t_1,\dots,t_{k-1}\) is nonzero. The same argument applies to \(B^{(1)}\).

On the boundary \(P=0\), so a point of \(\overline{\mathcal X}\) satisfies \(AB=0\). If \(A=0\ne B\), the component of \(d\Phi=B\,dA+A\,dB-c\,dP\) along \(dt_1,\dots,dt_{j_0-1}\) is \(B\,dA^{(0)}\neq0\), so the point is smooth. The case \(B=0\ne A\) is symmetric. If \(A=B=0\) and \(Z=\{j_0\}\), then \(d\Phi=-c\bigl(\prod_{i\ne j_0}t_i\bigr)dt_{j_0}\), which is nonzero because \(c\) and the coordinates outside \(Z\) are units at the point.

\emph{Step 3: the double zeros are thirty nodes.} If \(A=B=0\) and \(\#Z\ge2\), then \(d\Phi=0\) at the point, which is therefore singular. Both extreme blocks have size at least \(2\), because a block of size one gives the value \(1\). With five indices and at least three blocks the only possibility is \(j_0=2\), \(j_1=3\), that is, the ordered type \((2,1,2)\). Then \(A^{(0)}=1+t_1\) and \(B^{(1)}=1+t_4\), so the point is \((t_1,t_2,t_3,t_4)=(-1,0,0,-1)\). Every ordered partition of type \((2,1,2)\) gives exactly one such point, defined over \(R\), and there are \(5!/(2!\,1!\,2!)=30\) of them.

\emph{Step 4: the local form at a node.} At the node \((-1,0,0,-1)\) the function \(\theta_0=ct_1t_4\) is a unit with value \(c\). Put \(B'=B/\theta_0\). Then \(\Phi=\theta_0(AB'-t_2t_3)\), so near the node \(\overline{\mathcal X}\) is defined by
\begin{equation}\label{eq:node}
 AB'=t_2t_3 .
\end{equation}
The Jacobian matrix of \((A,B',t_2,t_3)\) with respect to \((t_1,t_2,t_3,t_4)\) at the node has determinant \(1/c\), a unit: the derivatives of \(A\) and \(B'\) with respect to \(t_1\) and \(t_4\) form the diagonal matrix \(\operatorname{diag}(1,1/c)\), and \(t_2,t_3\) are coordinates. Hence \((A,B',t_2,t_3)\) is an étale coordinate system over \(R\) near the node, and \eqref{eq:node} is a split ordinary double point in every fiber: it is the determinant of a \(2\times2\) matrix of independent coordinates.

\emph{Step 5: the small resolution.} For a two-element subset \(I\subset\{1,\dots,5\}\) let \(\mathcal Z_I\) be the closure in \(\overline{\mathcal X}\) of the locus in the divisor of the ordered partition \((I|I^c)\) where the two coordinates in \(I\) cancel. For \(I=\{1,2\}\) and the identity chart, \(\mathcal Z_I\) is defined by the ideal \((t_2,A)=(t_2,1+t_1)\). Two of these divisors meet only if their rays lie in a common cone, that is, if one of the two subsets contains the other, so the ten surfaces \(\mathcal Z_I\) are pairwise disjoint. They are the surfaces blown up in \cite[Definition~3.18]{HV}.

The ideal of \(\mathcal Z_I\) is invertible away from the nodes. Indeed, at a point of \(\mathcal Z_{\{1,2\}}\) with \(B\) a unit, \eqref{eq:chart} gives \(A=cP/B\in(t_2)\), so the ideal is \((t_2)\). At a point with \(B=0\) and \(Z=\{2\}\), the product \(t_1t_3t_4\) is a unit and \eqref{eq:chart} gives \(t_2=AB/(ct_1t_3t_4)\in(A)\), so the ideal is \((A)\). Every other point of \(\mathcal Z_{\{1,2\}}\) with \(B=0\) is a node by Step~3. To check that these generators are nonzerodivisors, work in the factorial ring \(R[t_1,\ldots,t_4]\). No \(t_j\) divides \(A\), \(B\) or \(\Phi\), as is seen from their constant terms. Hence \(\gcd(A,\Phi)=\gcd(A,cP)=1\), since \(c\) is a unit, and likewise \(\gcd(B,\Phi)=1\). Multiplication by \(A,B,t_2\) is therefore injective modulo \(\Phi\), also after localization. Hence the blowup \(\mathcal X\) of \(\overline{\mathcal X}\) along \(\bigcup_I\mathcal Z_I\) is an isomorphism away from the nodes.

The node of type \((I|\{m\}|K)\) lies on \(\mathcal Z_I\) and on no other center, and near it the ideal of \(\mathcal Z_I\) is \((A,t_2)\). The blowup of \((A,t_2)\) on \eqref{eq:node} has the two affine charts
\[
 (t_2=A\lambda,\ B'=\lambda t_3)
 \qquad\text{and}\qquad
 (A=t_2\lambda',\ t_3=\lambda' B'),
\]
which, after the indicated étale base change, are smooth over \(R\) with étale coordinates \((A,\lambda,t_3)\) and \((t_2,\lambda',B')\). The fiber over the node is the projective line of ratios \([A:t_2]=[1:\lambda]=[\lambda':1]\). The blowup of a coherent ideal on a projective \(R\)-scheme is projective, so \(\mathcal X\) is a smooth projective \(R\)-scheme. Its generic fiber is the small resolution of \cite[Definition~3.18]{HV}, that is, \(X_\varphi\).
\end{proof}

For \(c=c_\pm\) one has \(c^2-66c+1=0\) and \(\Nm_{F/\Q}(c)=1\). More generally, since \(c_++c_-=66\) and \(c_+c_-=1\),
\begin{equation}\label{eq:norms}
 \Nm_{F/\Q}(c-j)=1-66j+j^2,\qquad
 \bigl(\Nm(c-1),\Nm(c-9),\Nm(c-25)\bigr)=(-64,-512,-1024).
\end{equation}
All four numbers \(\Nm(c),\Nm(c-1),\Nm(c-9),\Nm(c-25)\) are \(\pm\) powers of \(2\). Lemma~\ref{lem:model} therefore applies to every localization of \(\cO_F[\frac12]\), and the cover has good reduction away from the two primes above \(2\). The prime above \(17\) is a place of good reduction; it is allowed in the ramification set of Section~\ref{sec:livne} only because it divides the modular level.

\subsection{The group actions, the projectors and the quotient}\label{subsec:quotient}

The symmetric group and the inversion act on the model, the group \(G_{10}\) acts freely, and the third cohomology of the quotient is the sign-isotypic part of the third cohomology of the cover.

\begin{lem}\label{lem:action}
Let \(R\) and \(c\) be as in Lemma~\textup{\ref{lem:model}}.
\begin{enumerate}
\item[(i)] The permutations of the coordinates and the inversion \(\iota\) extend to commuting \(R\)-automorphisms of \(\mathcal X\), which form a group \(\mathfrak S_5\times\langle\iota\rangle\).
\item[(ii)] In characteristic zero the group \(G_{10}=\langle\varrho,\iota\rangle\) acts freely on \(X_\varphi\). In particular, for the two fibers over \(F\), the quotient \(Y_\varphi\) is smooth and projective over \(F\) and \(\varpi\) is finite étale of degree \(10\).
\item[(iii)] In the special fiber the involution \(\iota\) has no fixed points.
\end{enumerate}
\end{lem}

\begin{proof}
(i) A permutation of the coordinates permutes the charts, preserves \eqref{eq:torus} and permutes the ten surfaces \(\mathcal Z_I\), so it acts on \(\overline{\mathcal X}\) and on its blowup \(\mathcal X\). The inversion corresponds to the automorphism \(u\mapsto-u\) of the fan. It maps the cone of an ordering to the cone of the reversed ordering and the orbit \(O(I_0|\cdots|I_\nu)\) to \(O(I_\nu|\cdots|I_0)\), and it preserves \eqref{eq:torus}. It therefore acts on \(\overline{\mathcal X}\), but it maps the center \(\mathcal Z_I\) to the surface \(\mathcal Z'_I\) in the divisor of \((I^c|I)\) where the inverse coordinates of \(I\) cancel. Consequently \(\iota\) is an isomorphism from \(\mathcal X\) to the blowup \(\mathcal X'\) of \(\overline{\mathcal X}\) along \(\bigcup_I\mathcal Z'_I\), and it suffices to identify \(\mathcal X'\) with \(\mathcal X\) over \(\overline{\mathcal X}\).

By the argument of Step~5 of the proof of Lemma~\ref{lem:model}, applied to the reversed ordering, both blowups are isomorphisms away from the nodes. At the node \((-1,0,0,-1)\) of the identity chart, of type \((I|\{m\}|K)\), the surface \(\mathcal Z'_K\) passes through the node and has ideal \((t_3,B)=(t_3,B')\). In the local ring of \eqref{eq:node},
\[
 B'\cdot(A,t_2)=(AB',t_2B')=(t_2t_3,t_2B')=t_2\cdot(B',t_3).
\]
Since \(t_2\) and \(B'\) are nonzerodivisors, \((B',t_3)=(B'/t_2)\cdot(A,t_2)\) as fractional ideals. Multiplication by \((B'/t_2)^n\) in degree \(n\) is an isomorphism of graded Rees algebras over the local ring, so the two blowups are canonically isomorphic near the node. These isomorphisms and the identity away from the nodes agree on the dense open complement of the thirty exceptional lines, and \(\mathcal X\) is separated, so they glue to an isomorphism \(\mathcal X'\simeq\mathcal X\) over \(\overline{\mathcal X}\). Composing gives the lift of \(\iota\). The square of the lift of \(\iota\) is the identity, and it commutes with every lifted permutation: these identities hold on the dense torus part and hence on the smooth separated resolution. The permutation action is faithful, since the first blocks of the thirty node labels range over all two-element subsets. Inversion exchanges the first and last blocks. For a fixed first block there is more than one possible last block, so its action on labels differs from every permutation action. The group is thus the asserted direct product.

(iii) A fixed point of \(\iota\) on the torus satisfies \(x_j^{-1}=\epsilon x_j\) for a scalar \(\epsilon\), hence \(x_j^2=\epsilon^{-1}\) for all \(j\). As in Step~1 of the proof of Lemma~\ref{lem:model} this gives \(c\in\{1,9,25\}\), which is excluded. The orbit \(O(I_0|\cdots|I_\nu)\) with \(\nu\ge1\) is mapped to \(O(I_\nu|\cdots|I_0)\), which is a different orbit because \(I_0\ne I_\nu\). Hence \(\iota\) has no fixed point on the boundary of \(\overline{\mathcal X}\), and none on \(\mathcal X\) away from the exceptional lines. The node of type \((I|\{m\}|K)\) is mapped to the node of type \((K|\{m\}|I)\), so the exceptional lines are permuted without fixed lines. The same arguments apply in characteristic zero.

(ii) By (iii) in characteristic zero, \(\iota\) acts freely. Let \(\varrho'\) be a nontrivial power of \(\varrho\); it is again a five-cycle. A fixed point of \(\varrho'\) on the torus is a projective eigenvector of a cyclic permutation matrix, so after relabeling \(x_{j+1}=\epsilon x_j\) for all \(j\) modulo \(5\) with \(\epsilon^5=1\). If \(\epsilon=1\), all coordinates are equal and \(c=\sigma_+\sigma_-=25\). If \(\epsilon\) is a primitive fifth root of unity, then \(\sigma_+=x_1\sum_{j=0}^4\epsilon^j=0\) and \(c=0\). Both are excluded. An orbit \(O(I_0|\cdots|I_\nu)\) is fixed by \(\varrho'\) only if \(\varrho'(I_i)=I_i\) for every \(i\); since \(\varrho'\) is transitive on \(\{1,\dots,5\}\), this forces \(\nu=0\). The exceptional lines are permuted without fixed lines for the same reason. Finally, an element \(\iota\varrho'\) of \(G_{10}\) has square \(\varrho'^2\), a nontrivial five-cycle; a fixed point of \(\iota\varrho'\) would be a fixed point of \(\varrho'^2\). Hence \(G_{10}\) acts freely. The quotient of a smooth projective variety by a free action of a finite group is smooth and projective, and the quotient map is finite étale of degree \(\#G_{10}=10\).
\end{proof}

By \cite[\S2 and Remark~4.8]{Dummigan} the quotient \(Y_\varphi\) is the threefold of Dummigan's conjecture, there denoted \(X_\varphi\). The remaining statements concern the cohomology of the cover. Let \(H^3\) denote \(H^3(X_\varphi)\) in either of two realizations: the Betti cohomology \(H^3(X_\varphi(\C),\Q)\) for an embedding \(F\hookrightarrow\C\), with its rational Hodge structure, or the étale cohomology \(H^3_{\et}(X_{\varphi,\overline F},\Q_\ell)\), with its action of \(G_F\). Under the comparison isomorphism the two realizations correspond, compatibly with cup product and with the action of automorphisms. The cup-product pairing \(\langle\ ,\ \rangle\) on \(H^3\) is alternating and nondegenerate, with values in \(\Q(-3)\) as a pairing of rational Hodge structures (in \(\Q\) after the choice of orientation), or in \(\Q_\ell(-3)\) in the étale realization.

For \(j=4,5\) let \(\mathfrak S_j\) be the symmetric group on the first \(j\) coordinates, so that \(\mathfrak S_4\) fixes the fifth index, and let
\[
 e_j=\frac{1}{j!}\sum_{w\in\mathfrak S_j}\sgn(w)\,w^* .
\]
These operators commute with \(G_F\), because each permutation is defined on the symmetric family over \(\Q\) and specializes to an automorphism over \(F\). They are idempotents and self-adjoint for the cup product, since \((w^*)^{-1}=(w^{-1})^*\), \(\langle w^*a,w^*b\rangle=\langle a,b\rangle\) and \(\sgn(w^{-1})=\sgn(w)\). In the group algebra \(w\,e_5=\sgn(w)e_5\) for every \(w\in\mathfrak S_5\), and in particular \(e_4e_5=e_5e_4=e_5\). Put
\begin{equation}\label{eq:VHT}
 V=e_4H^3,\qquad \HY=e_5H^3,\qquad \Vb=(1-e_5)V .
\end{equation}
Since \(e_5\) is a self-adjoint idempotent with \(e_5e_4=e_4e_5\), \(V=\HY\oplus\Vb\) and the two summands are orthogonal.

The next lemma uses the following input. Consider the five-parameter Hulek--Verrill family near \(\mathbf a=(1:1:1:1:1:c)\), with the coordinates \(\log(a_i/a_6)\), \(1\le i\le5\), on its tangent space; \(\mathfrak S_5\) acts on this tangent space by permuting the coordinates, as the permutation representation \(\mathrm{Perm}_5\). Let \(\Omega\) be the residue form \(\Res\bigl(\omega/(\sigma_+\sum_ja_j/x_j-a_6)\bigr)\) with \(\omega=\bigwedge_{j=2}^5d\log(x_j/x_1)\); it spans \(H^{3,0}\).

\begin{enumerate}
\item[(X1)] \emph{\cite[\S3.4]{XW}.} The Kodaira--Spencer map of the five-parameter family, followed by contraction with \(\Omega\), is an \(\mathfrak S_5\)-equivariant isomorphism \(\KS\colon\mathrm{Perm}_5\otimes\sgn\to H^{2,1}(X_\varphi)\). In particular the class of \(\nabla_\theta\Omega\) in \(H^{2,1}=F^2/F^3\) is nonzero for every nonzero tangent vector \(\theta\), and \(w^*\) acts on \(\Omega\) by \(\sgn(w)\).
\end{enumerate}

\begin{lem}\label{lem:S5}
The action on the middle cohomology has the following decomposition.
\begin{enumerate}
\item[(i)] As a representation of \(\mathfrak S_5\) over \(\Q\),
\[
 H^3\simeq \sgn^{\oplus4}\oplus(\sgn\otimes\St)^{\oplus2},
\]
where \(\St\) is the four-dimensional sum-zero subrepresentation of \(\mathrm{Perm}_5\).
\item[(ii)] \(\HY\) has rank \(4\) and Hodge numbers \((1,1,1,1)\); \(V\) has rank \(6\) and Hodge numbers \((1,2,2,1)\); \(\Vb\) has rank \(2\) and is of type \((2,1)+(1,2)\).
\item[(iii)] The pullback \(\varpi^*\) is a \(G_F\)-equivariant isomorphism from \(H^3(Y_\varphi)\) onto \(\HY=H^3(X_\varphi)^{G_{10}}\), and \(\langle\varpi^*a,\varpi^*b\rangle=10\langle a,b\rangle\).
\end{enumerate}
\end{lem}

\begin{proof}
(i) By (X1), \(H^{3,0}\simeq\sgn\) and \(H^{2,1}\simeq\mathrm{Perm}_5\otimes\sgn\simeq\sgn\oplus(\sgn\otimes\St)\). Complex conjugation commutes with the action and gives \(H^{0,3}\simeq\sgn\) and \(H^{1,2}\simeq\sgn\oplus(\sgn\otimes\St)\). Hence \(H^3\otimes\C\) has the stated decomposition. Representations of a finite group over \(\Q\) are determined by their characters, and the characters of \(\sgn\) and \(\St\) are rational, so the decomposition holds over \(\Q\).

(ii) The projector \(e_5\) is the projector onto the \(\sgn\)-isotypic part, which by the proof of (i) contains one line of each Hodge type. The restriction of \(\sgn\) to \(\mathfrak S_4\) is the sign character of \(\mathfrak S_4\), and the restriction of \(\sgn\otimes\St\) is \(\sgn\otimes(\one\oplus\St_3)\), which contains the sign character exactly once. Hence \(e_4\) has rank \(4+2=6\) on \(H^3\), with one additional line in each of \(H^{2,1}\) and \(H^{1,2}\) coming from the two copies of \(\sgn\otimes\St\). These two lines span \(\Vb\otimes\C\).

(iii) By Lemma~\ref{lem:action}(ii), \(\varpi\) is a finite étale Galois covering with group \(G_{10}\), defined over \(F\). For coefficients of characteristic zero, \(\varpi_*\varpi^*=10\) and \(\varpi^*\varpi_*=\sum_{\gamma\in G_{10}}\gamma^*\), so \(\varpi^*\) is injective with image \(H^3(X_\varphi)^{G_{10}}\), and it is \(G_F\)-equivariant. The pairing identity holds because \(\varpi\) has degree \(10\).

It remains to compute the invariants. The five-cycle \(\varrho\) is an even permutation, so it acts trivially on \(\sgn^{\oplus4}=\HY\). On \(\St\) it acts with the four primitive fifth roots of unity as eigenvalues, so \(\sgn\otimes\St\) has no \(\varrho\)-invariants. Hence \(H^3(X_\varphi)^{\langle\varrho\rangle}=\HY\). The inversion commutes with \(\mathfrak S_5\), so it preserves \(\HY\) and its Hodge decomposition. It preserves the form \(\omega\), since each \(d\log(x_j/x_1)\) changes sign and there are four of them, and it preserves the equation \(\sigma_+\sigma_-=c\), so \(\iota^*\Omega=\Omega\). Moreover the constructions of Lemmas~\ref{lem:model} and~\ref{lem:action} apply over the open subset of the \(c\)-line where \(c(c-1)(c-9)(c-25)\neq0\), so \(\iota\) acts fiberwise on the symmetric one-parameter family of small resolutions, and \(\iota^*\) commutes with the Gauss--Manin derivative \(\nabla_{\partial_c}\). The tangent vector \(\partial_c\) has equal log-ratio coordinates, so it spans the \(\mathfrak S_5\)-invariant line of \(\mathrm{Perm}_5\), and by (X1) the class of \(\nabla_{\partial_c}\Omega\) spans \(\HY^{2,1}\). Hence \(\iota^*\) is the identity on \(\HY^{3,0}\oplus\HY^{2,1}\). Since the induced endomorphism of Betti cohomology is \(\Q\)-linear, its complexification commutes with complex conjugation and is the identity on \(\HY\). Therefore \(H^3(X_\varphi)^{G_{10}}=\HY\) in Betti cohomology, and by comparison in étale cohomology. The rank \(4\) agrees with \(h^{2,1}(Y_\varphi)=1\) \cite{CdOEV}; Xiao and Wu record that \(\iota\) acts trivially on all of \(H^3(X_\varphi)\) \cite[Remark~3.4.1]{XW}, which is not needed here.
\end{proof}

\subsection{Tate classes and point counts}\label{subsec:tate}

The Lefschetz trace formula relates the point counts of the reductions of \(X_\varphi\) to the trace of Frobenius on \(H^3\). This requires the Frobenius action on the even-degree cohomology, which consists of Tate classes.

\begin{lem}\label{lem:tate}
Let \(\varphi\in\{\varphi_\pm\}\), let \(v\) be a finite place of \(F\) not above \(2\), let \(\kappa\) be a finite extension of \(\kappa(v)\) with \(q=\#\kappa\), and let \(\ell\) be a prime different from the characteristic of \(\kappa\). Then \(H^1=H^5=0\) for \(X_{\varphi,\overline F}\), the space \(H^2\) has dimension \(45\) and all eigenvalues of the Frobenius of \(\kappa\) on it are equal to \(q\), and all eigenvalues on \(H^4\) are equal to \(q^2\). Consequently
\begin{equation}\label{eq:lefschetz}
 \#\mathcal X(\kappa)=1+45q+45q^2+q^3-\Tr\bigl(\Fr_\kappa\mid H^3_{\et}(X_{\varphi,\overline F},\Q_\ell)\bigr).
\end{equation}
\end{lem}

\begin{proof}
The small resolutions form a smooth projective family over the parameters with no torus singularity, so their Hodge numbers are constant, and they are \(h^{1,0}=h^{2,0}=0\), \(h^{1,1}=45\) and \(h^{2,1}=5\) \cite[\S3.2.5 and Proposition~4.8]{HV}. Hence \(b_1=b_5=0\), \(b_2=b_4=45\) and \(b_3=12\). By Lemma~\ref{lem:model} and smooth and proper base change, the étale cohomology of \(X_{\varphi,\overline F}\) is unramified at \(v\) and isomorphic, compatibly with Frobenius, to that of the geometric special fiber.

Let \(\widehat{\mathcal X}\) be the blowup of \(\mathcal X\) along its thirty exceptional lines. On the chart \(t_2=A\lambda,\ B'=\lambda t_3\) of the proof of Lemma~\ref{lem:model}, the exceptional line has ideal \((A,t_3)\), and the preimage of the maximal ideal \((A,B',t_2,t_3)\) of the node is \((A,\lambda t_3,A\lambda,t_3)=(A,t_3)\). The same holds on the other chart with \((t_2,B')\). Hence \(\widehat{\mathcal X}\) is also the blowup of \(\overline{\mathcal X}\) at its thirty nodes. Its exceptional divisor over a node is the projectivized tangent cone of \eqref{eq:node}, the quadric \(AB'=t_2t_3\), and on the first chart it is parametrized by \([A:B':t_2:t_3]=[A:\lambda t_3:A\lambda:t_3]\), the Segre embedding of \(([1:\lambda],[A:t_3])\). These quadrics are isomorphic to \(\PP^1\times\PP^1\) over \(R\), with both rulings defined over \(R\). To apply the argument of \cite[Proposition~6.1]{HV} at a place of \(F\), first work on the geometric generic fiber. Hulek and Verrill show over \(\C\) that restriction from the ambient toric fourfold to the nodal threefold is an isomorphism on \(H^2\): smoothing an ordinary double point in dimension three preserves \(H^2\), and the ambient toric divisor classes restrict to a basis on a general smooth anticanonical member. Betti--étale comparison for this restriction map transfers the isomorphism to \(\overline F\). The toric fourfold is split over \(F\), so its degree-two classes are spanned by divisor classes defined over \(F\). For the blowup of the nodes the Leray spectral sequence gives the \(G_F\)-equivariant exact sequence
\[
 0\longrightarrow H^2(\overline{\mathcal X}_{\overline F})
 \longrightarrow H^2(\widehat{\mathcal X}_{\overline F})
 \longrightarrow \bigoplus_{a=1}^{30}H^2(Q_{a,\overline F}).
\]
Indeed the fibers are points or the connected quadrics \(Q_a\), whose \(H^1\) vanishes, so the degree-one higher direct image vanishes. Every node and both rulings of its quadric are defined over \(F\). Thus the two outside terms are sums of copies of \(\Q_\ell(-1)\). The operator of geometric Frobenius at \(v\) on the middle term has only the eigenvalue \(\#\kappa(v)\), even if one uses only the exact sequence. The large resolution is smooth and proper over \(\cO_{F,v}\) (it is the blowup of the smooth model along disjoint smooth relative lines), so smooth proper base change transfers this eigenvalue statement to the special fiber. The Frobenius for \(\kappa/\kappa(v)\) raises eigenvalues to the power \([\kappa:\kappa(v)]\), giving \(q\).

The blowup formula for the blowup of the smooth threefold \(\mathcal X_\kappa\) along thirty disjoint lines gives a Frobenius-equivariant decomposition
\[
 H^i(\widehat{\mathcal X}_{\overline\kappa})\simeq H^i(\mathcal X_{\overline\kappa})\oplus\bigoplus_{30}H^{i-2}(\PP^1_{\overline\kappa})(-1).
\]
For \(i=2\) this shows that all eigenvalues of Frobenius on \(H^2(\mathcal X_{\overline\kappa})\) equal \(q\). For \(i=3\) it shows that \(H^3\) of the two resolutions agree. Poincaré duality identifies \(H^4\) with the dual of \(H^2\) twisted by \(\Q_\ell(-3)\), so all eigenvalues on \(H^4\) equal \(q^3/q=q^2\). The Grothendieck--Lefschetz trace formula now gives \eqref{eq:lefschetz}.
\end{proof}

\section{Specialization of the rank-four variation}\label{sec:planes}

The two \(G_F\)-stable planes of Theorem~\ref{thm:A} are produced here. They come from a rank-four subvariation of Hodge structure constructed by Xiao and Wu on a curve that meets the symmetric locus exactly at the two quadratic fibers. Following \cite[\S7.2]{XW}, the subvariation is descended to an arithmetic local system over \(\Q\) and then specialized at the two \(F\)-points.

\subsection{The special curve and its two quadratic points}\label{subsec:specialcurve}

The curve \(\Xi\) lies in the two-parameter subfamily with coefficients \(\mathbf a=(1,1,1,1,M,-s)\), that is,
\[
 \sigma_+(x)\Bigl(\frac1{x_1}+\frac1{x_2}+\frac1{x_3}+\frac1{x_4}+\frac{M}{x_5}\Bigr)=-s .
\]
At \(M=1\) this is \eqref{eq:torus} with \(c=-s\). Let
\[
 \Xi\colon (s+M)^2+64s=0 .
\]
The parameter \(\mu=-M/s\) identifies \(\Xi\) with an open subset of the projective line:
\[
 s=-\frac{64}{(\mu-1)^2},\qquad M=\frac{64\mu}{(\mu-1)^2},\qquad s+M=\frac{64}{\mu-1}.
\]
Let \(\Xi^\circ\subset\Xi\) be the complement of \(\mu\in\{0,1,9,25,\infty\}\), the smooth open of \cite[\S5.1]{XW}. Setting \(M=1\) in the equation of \(\Xi\) gives \(s^2+66s+1=0\), whose roots are \(s=-c_\pm\). They give two \(F\)-points
\[
 \xi_\pm=(s,M)=(-c_\pm,1),\qquad \mu(\xi_\pm)=\frac1{c_\pm}=\varphi_\pm\notin\{0,1,9,25\},
\]
so \(\xi_\pm\in\Xi^\circ(F)\), and the fiber over \(\xi_\pm\) is \(X_{\varphi_\pm}\). Differentiating the equation of \(\Xi\) at \(M=1\) gives \((s+1)(\dot s+\dot M)+32\dot s=0\), so a tangent vector of \(\Xi\) at \(\xi_\pm\) is
\begin{equation}\label{eq:tangent}
 (\dot s,\dot M)=\bigl(s+1,\,-(s+33)\bigr),\qquad s+33=\pm8d\ne0 .
\end{equation}

The following statements are taken from Xiao and Wu. Let \(\Xi^\circ_\C\) denote the base change to \(\C\).

\begin{enumerate}
\item[(X2)] \emph{\cite[\S\S3.1--3.3 and Appendix~D]{XW}.} The small resolutions of the two-parameter family over \(\Xi^\circ\) form a smooth projective morphism \(\pi_\Xi\colon\mathcal X_\Xi\to\Xi^\circ\) defined over \(\Q\), on which \(\mathfrak S_4\) acts fiberwise by permuting \(x_1,\dots,x_4\). Its fibers over \(\xi_\pm\) are \(X_{\varphi_\pm}\), with the restricted action of \(\mathfrak S_4\subset\mathfrak S_5\).
\item[(X3)] \emph{\cite[Proposition~5.4.1 and \S5.1]{XW}.} Let \(V=e_4R^3\pi_{\Xi*}\Q\), a polarized variation of Hodge structure of rank \(6\) over \(\Xi^\circ_\C\). There is a sub-variation \(W\subset V\) of rank \(4\) with Hodge numbers \((1,1,1,1)\) whose monodromy representation of \(\pi_1(\Xi^\circ(\C))\) is absolutely irreducible. Its orthogonal complement \(D=W^\perp\) has rank \(2\) and is of type \((2,1)+(1,2)\). The construction uses the computations C1, C1b and C2 of \cite[\S5.1]{XW}.
\end{enumerate}

Since \(V^{3,0}\) is one-dimensional and \(W\) has \(h^{3,0}=1\), the fiber of \(W\) contains \(\Omega\). By Griffiths transversality and the flatness of \(W\), the class of \(\nabla_\theta\Omega\) in \(\operatorname{Gr}_F^2\) lies in \(W^{2,1}\) for every tangent vector \(\theta\) of \(\Xi^\circ\). At either symmetric point \(\xi_\pm\) and for \(\theta\ne0\), (X1) shows that this class is nonzero. It therefore spans \(W_{\xi_\pm}^{2,1}\), which is a line by (X3).

\subsection{Descent to the arithmetic fundamental group}\label{subsec:descent}

Xiao and Wu descend both summands over the whole curve \cite[Lemma~7.2.1 and \S7.2]{XW}. We give the linear argument and a proof of absolute irreducibility after coefficient extension, then specialize at the two quadratic points.

\begin{lem}\label{lem:normal}
Let \(\Pi_0\) be a normal subgroup of a group \(\Pi\), let \(K\) be a field, and let \(V\) be a finite-dimensional \(K\)-linear representation of \(\Pi\) with a \(\Pi\)-equivariant alternating pairing with values in a one-dimensional representation. Suppose \(V|_{\Pi_0}=W\oplus D\), where \(D=W^\perp\), \(W\) is an irreducible \(K[\Pi_0]\)-module, \(\dim W=4\) and \(\dim D=2\). Then \(W\) and \(D\) are \(\Pi\)-stable.
\end{lem}

\begin{proof}
Let \(W'\subseteq V\) be a \(\Pi_0\)-stable subspace of dimension \(4\), and let \(p_W\) and \(p_D\) be the projections of \(V=W\oplus D\), which are \(\Pi_0\)-equivariant. The image \(p_W(W')\) is \(\Pi_0\)-stable and nonzero, since \(W'\not\subseteq D\) for dimension reasons. By irreducibility \(p_W(W')=W\), and \(p_W|_{W'}\) is an isomorphism because both spaces have dimension \(4\). Hence \(W'\) is the graph of the \(\Pi_0\)-equivariant map \(\psi=p_D\circ(p_W|_{W'})^{-1}\colon W\to D\). The kernel of \(\psi\) is a \(\Pi_0\)-stable subspace of the irreducible module \(W\); it is not \(0\), since \(\dim D<\dim W\), so it is \(W\) and \(\psi=0\). Thus \(W'=W\): the subspace \(W\) is the only \(\Pi_0\)-stable subspace of dimension \(4\).

For \(a\in\Pi\) and \(n\in\Pi_0\) one has \(n(aW)=a(a^{-1}na)W=aW\), by normality. So \(aW\) is a \(\Pi_0\)-stable subspace of dimension \(4\), and \(aW=W\). If \(w\in W\) and \(y\in D\), then \(\langle w,ay\rangle\) is a nonzero multiple of \(\langle a^{-1}w,y\rangle=0\), so \(aD\subseteq W^\perp=D\).
\end{proof}

\begin{prop}\label{prop:descent}
Let \(\ell\) be a prime and \(V_\ell=e_4R^3\pi_{\Xi*}\Q_\ell\), a lisse sheaf on \(\Xi^\circ\) over \(\Q\). There are lisse subsheaves \(W_\ell,D_\ell\subset V_\ell\) on \(\Xi^\circ\), defined over \(\Q\), with the following properties.
\begin{enumerate}
\item[(i)] Under the comparison isomorphism at any point of \(\Xi^\circ(\C)\), \(W_\ell\) and \(D_\ell\) correspond to \(W\otimes\Q_\ell\) and \(D\otimes\Q_\ell\).
\item[(ii)] \(W_\ell\) is absolutely irreducible under the geometric fundamental group \(\pi_1(\Xi^\circ_{\overline\Q})\), and \(D_\ell=W_\ell^\perp\) for the cup-product pairing.
\item[(iii)] For either choice \(\xi=\xi_\pm\), put \(V_{\ell,\xi}=e_4H^3_{\et}(X_{\varphi,\overline F},\Q_\ell)\). The fibers \(W_{\ell,\xi}\) and \(D_{\ell,\xi}\) are \(G_F\)-stable subspaces of \(V_{\ell,\xi}\). For either embedding \(F\hookrightarrow\C\), comparison identifies these fibers with the scalar extensions of \(W_\xi\) and \(D_\xi\), respectively.
\end{enumerate}
\end{prop}

\begin{proof}
Fix an embedding \(\overline\Q\hookrightarrow\C\) and a base point \(b\in\Xi^\circ(\overline\Q)\). The étale fundamental group \(\Pi_0=\pi_1(\Xi^\circ_{\overline\Q},b)\) is identified with the profinite completion of the topological fundamental group \(\pi_1^{\mathrm{top}}=\pi_1(\Xi^\circ(\C),b)\). The topological monodromy representation \(\pi_1^{\mathrm{top}}\to\mathrm{GL}(V_b)\) preserves the full lattice \(\Lambda_b=V_b\cap(H^3(X_b,\Z)/{\rm torsion})\) inside rational Betti cohomology, and its continuous extension to the profinite completion, with values in \(\mathrm{GL}(\Lambda_b\otimes\Z_\ell)\), is the monodromy of the lisse sheaf \(V_\ell\) under the comparison isomorphism \(V_{\ell,b}\simeq V_b\otimes\Q_\ell\). Put \(W_{\ell,b}=W_b\otimes\Q_\ell\) and \(D_{\ell,b}=D_b\otimes\Q_\ell\). These subspaces are stable under the image of \(\pi_1^{\mathrm{top}}\), which is dense in the image of \(\Pi_0\), and the stabilizer of a subspace is closed. Hence they are \(\Pi_0\)-stable, and they define lisse subsheaves of \(V_\ell\) on \(\Xi^\circ_{\overline\Q}\). This proves (i) over \(\overline\Q\).

For (ii), let \(\mathcal A\subseteq\End_\Q(W_b)\) be the \(\Q\)-span of the topological monodromy operators. By Burnside's theorem, absolute irreducibility of \(W\) means \(\mathcal A\otimes\C=\End_\C(W_b\otimes\C)\), that is, \(\dim_\Q\mathcal A=16\). Then \(\mathcal A\otimes\overline\Q_\ell=\End(W_b\otimes\overline\Q_\ell)\), so \(W_b\otimes\overline\Q_\ell\) is irreducible under \(\pi_1^{\mathrm{top}}\), and a fortiori under \(\Pi_0\). The cup product followed by the trace map \(R^6\pi_{\Xi*}\Q_\ell\simeq\Q_\ell(-3)\) is a nondegenerate alternating pairing on \(V_\ell\), equivariant for the arithmetic fundamental group, and it restricts to the Betti pairing under comparison. Hence \(D_{\ell,b}=W_{\ell,b}^\perp\).

The variety \(\Xi^\circ\) is geometrically connected over \(\Q\), so there is an exact sequence
\[
 1\longrightarrow\Pi_0
 \longrightarrow\Pi=\pi_1(\Xi^\circ,b)\longrightarrow G_\Q\longrightarrow1 .
\]
Lemma~\ref{lem:normal}, applied with \(K=\Q_\ell\) and the pairing with values in \(\Q_\ell(-3)\), shows that \(W_{\ell,b}\) and \(D_{\ell,b}\) are \(\Pi\)-stable. Hence \(W_\ell\) and \(D_\ell\) are lisse subsheaves defined over \(\Q\).

For (iii), the \(F\)-point \(\xi\) induces a homomorphism \(G_F\to\pi_1(\Xi^\circ,\overline\xi)\), and the stalk \(V_{\ell,\overline\xi}\) with this action of \(G_F\) is \(e_4H^3_{\et}(X_{\varphi,\overline F},\Q_\ell)\) by (X2) and proper base change. An étale path from \(b\) to \(\overline\xi\) identifies the two fundamental groups and the two stalks; the subspaces \(W_{\ell,\overline\xi}\) and \(D_{\ell,\overline\xi}\) do not depend on the path, because two paths differ by an element of \(\Pi\), which preserves \(W_\ell\) and \(D_\ell\). Hence they are \(G_F\)-stable. For either embedding \(F\hookrightarrow\C\), choose a topological path in the connected complex curve to the corresponding complex point. Comparison takes its parallel transport to transport along the associated étale path. By (i) and path independence, the resulting subspaces are exactly the Betti fibers tensored with \(\Q_\ell\).
\end{proof}

\subsection{The two planes of the quotient}\label{subsec:twoplanes}

At each quadratic point the subvariation \(W\) and the sign-isotypic part \(\HY\) meet in a plane, and its orthogonal complement in \(\HY\) is the image of \(D\) under the sign projector. Fix \(\xi\in\{\xi_\pm\}\) and the corresponding \(\varphi\). In Betti and in \(\ell\)-adic cohomology put
\begin{equation}\label{eq:planes}
 U=\HY\cap W_\xi,\qquad U^\perp=\{h\in\HY:\langle h,U\rangle=0\},
\end{equation}
and write \(U_\ell,U^\perp_\ell\) in the \(\ell\)-adic realization, or \(U_{\ell,\varphi}\) when the fiber has to be specified.

\begin{prop}\label{prop:planes}
At each of the two points \(\xi_\pm\), the planes have the following properties.
\begin{enumerate}
\item[(i)] In Betti cohomology \(U\) is a rational sub-Hodge structure of \(\HY\) of rank \(2\) and type \((3,0)+(0,3)\), and the pairing on \(U\) is nondegenerate.
\item[(ii)] For every \(\ell\), \(U_\ell=U\otimes\Q_\ell\) under comparison. The planes \(U_\ell\) and \(U^\perp_\ell\) are \(G_F\)-stable, \(\HY=U_\ell\oplus U^\perp_\ell\) orthogonally, and \(\det U_\ell\simeq\det U_\ell^\perp\simeq\Q_\ell(-3)\).
\item[(iii)] The projector \(e_5\) restricts to isomorphisms \(D_\xi\to U^\perp\) and \(D_{\ell,\xi}\to U^\perp_\ell\), the second being \(G_F\)-equivariant. In particular \(U^\perp\) is of type \((2,1)+(1,2)\).
\end{enumerate}
\end{prop}

\begin{proof}
(i) Both \(\HY\) and \(W_\xi\) are rational sub-Hodge structures of \(V_\xi\), so \(U\) is a rational sub-Hodge structure and \((U\otimes\C)^{p,q}=\HY^{p,q}\cap W_\xi^{p,q}\). Both contain \(V^{3,0}=H^{3,0}\), which is one-dimensional, hence also \(V^{0,3}\). In the coordinates of (X1) a tangent vector \((\dot s,\dot M)\) of the \((s,M)\)-plane at \(\xi\) has log-ratio coordinates
\begin{equation}\label{eq:logratios}
 \Bigl(-\frac{\dot s}{s},\ -\frac{\dot s}{s},\ -\frac{\dot s}{s},\ -\frac{\dot s}{s},\ \dot M-\frac{\dot s}{s}\Bigr),
\end{equation}
because \(M=1\) at \(\xi\). The vector \((1,0)\), tangent to \(M=1\), has equal coordinates and spans the \(\mathfrak S_5\)-invariant line of \(\mathrm{Perm}_5\), so by (X1) its Kodaira--Spencer class spans \(\HY^{2,1}\). The tangent vector \eqref{eq:tangent} of \(\Xi\) has \(\dot M\ne0\), so it is not proportional to \((1,0)\), and by the injectivity in (X1) its Kodaira--Spencer class spans a line \(W_\xi^{2,1}\) different from \(\HY^{2,1}\) inside the two-dimensional space \(V^{2,1}\). Hence \(\HY^{2,1}\cap W_\xi^{2,1}=0\), and by conjugation \(\HY^{1,2}\cap W_\xi^{1,2}=0\). Thus \(U\otimes\C=H^{3,0}\oplus H^{0,3}\). The pairing \(\langle\Omega,\overline\Omega\rangle\) is a nonzero multiple of \(\int\Omega\wedge\overline\Omega\neq0\), so the pairing on \(U\) is nondegenerate.

(ii) By Proposition~\ref{prop:descent}(iii), \(W_{\ell,\xi}=W_\xi\otimes\Q_\ell\), and \(\HY\otimes\Q_\ell\) is the étale \(\HY\) because comparison commutes with \(e_5\). The intersection is the kernel of the difference of the two inclusions into \(V\), and formation of kernels commutes with the flat extension \(\Q\to\Q_\ell\). Hence \(U_\ell=U\otimes\Q_\ell\), of dimension \(2\), with nondegenerate pairing by (i). It is \(G_F\)-stable as an intersection of \(G_F\)-stable subspaces. The pairing on \(\HY\) is nondegenerate, because \(e_5\) is a self-adjoint idempotent, so \(\HY=U_\ell\oplus U^\perp_\ell\) orthogonally, and \(U_\ell^\perp\) is \(G_F\)-stable because the pairing is \(G_F\)-equivariant up to the character \(\Q_\ell(-3)\). A nondegenerate alternating \(G_F\)-equivariant pairing on a plane with values in \(\Q_\ell(-3)\) identifies its second exterior power with \(\Q_\ell(-3)\), which gives the determinants.

(iii) The argument is the same in both realizations. For \(h\in\HY\) and \(y\in D_\xi\) self-adjointness gives \(\langle h,e_5y\rangle=\langle e_5h,y\rangle=\langle h,y\rangle\). Hence the annihilator of \(e_5D_\xi\) in \(\HY\) is \(\HY\cap D_\xi^\perp\). Since the pairing on \(V_\xi\) is nondegenerate and \(V_\xi=W_\xi\oplus D_\xi\) with \(D_\xi=W_\xi^\perp\), one has \(D_\xi^\perp=W_\xi\), so the annihilator is \(\HY\cap W_\xi=U\). As the pairing on \(\HY\) is nondegenerate, \(e_5D_\xi=U^\perp\), which has dimension \(2=\dim D_\xi\). So \(e_5|_{D_\xi}\colon D_\xi\to U^\perp\) is surjective between spaces of equal dimension, hence an isomorphism. In the \(\ell\)-adic realization it is \(G_F\)-equivariant because \(e_5\) commutes with \(G_F\) and \(D_{\ell,\xi}\) is \(G_F\)-stable. In Betti cohomology \(e_5\) is a morphism of Hodge structures, so \(U^\perp\simeq D_\xi\) is of type \((2,1)+(1,2)\).
\end{proof}

\section{The elliptic plane in the quotient}\label{sec:elliptic}

The plane \(U^\perp\) is now identified with \(H^1(C_c)(-1)\). The plane \(U^\perp\) lies in the sign-isotypic part \(\HY\), which contains none of the Gysin images of the ruled surfaces used below, so it is reached in two moves. First \(D_\xi\) is transported to the plane \(\Vb\) outside \(\HY\) by the complementary projection; then \(\Vb\) is located inside the span of the Gysin images of ten elliptic ruled surfaces.

\subsection{A second projection from the special curve}\label{subsec:projection}

The projection \(1-e_5\) maps \(D_\xi\) into \(\Vb\), and the tangent computation below shows that this map is not zero.

\begin{prop}\label{prop:projection}
At either \(\xi_\pm\) the projection \(1-e_5\colon D_\xi\to\Vb\) is an isomorphism, in Betti cohomology and, \(G_F\)-equivariantly, in the \(\ell\)-adic realization for every \(\ell\). Consequently \(U^\perp_\ell\simeq V_{\flat,\ell}\) as \(G_F\)-representations.
\end{prop}

\begin{proof}
We compute over \(\C\) first. By (X1) the sign projector \(e_5\) on \(H^{2,1}\simeq\mathrm{Perm}_5\otimes\sgn\) corresponds to the projector \(\frac1{120}\sum_w w\) on \(\mathrm{Perm}_5\), that is, to the average of the five coordinates. For a local unit \(u\), the product rule gives \(\nabla_\theta(u\Omega)=u\nabla_\theta\Omega+\theta(u)\Omega\). The second term belongs to \(F^3\), so the graded class is multiplied by \(u(\xi)\ne0\). Its line and the nonvanishing of its sign projection are independent of the normalization. By the end of Section~\ref{subsec:specialcurve}, \(W_\xi^{2,1}\) is spanned by the Kodaira--Spencer class of the tangent vector \eqref{eq:tangent}. By \eqref{eq:logratios} the average of its log-ratio coordinates is
\begin{equation}\label{eq:average}
 \frac{\dot M}{5}-\frac{\dot s}{s}
 =\frac{-s(s+33)-5(s+1)}{5s}
 =\frac{-s^2-38s-5}{5s}
 =\frac{28s-4}{5s},
\end{equation}
where the last equality uses \(s^2=-66s-1\). Since \(s=-c_\pm\) is irrational, \(s\ne1/7\) and the average is nonzero. Hence \(e_5W_\xi^{2,1}\neq0\).

Suppose that \((1-e_5)D_\xi=0\). Then \(D_\xi\subseteq\HY\), and \(D_\xi=e_5D_\xi=U^\perp\) by Proposition~\ref{prop:planes}(iii). For \(w\in W_\xi\) and \(y\in D_\xi\), self-adjointness gives \(\langle e_5w,y\rangle=\langle w,e_5y\rangle=\langle w,y\rangle=0\). Hence \(e_5W_\xi\subseteq\HY\cap(U^\perp)^\perp=U\). This contradicts \(e_5W_\xi^{2,1}\ne0\), since \(U\) has no part of type \((2,1)\) by Proposition~\ref{prop:planes}(i). Thus \((1-e_5)|_{D_\xi}\) is nonzero. It is a morphism of rational Hodge structures between two planes of type \((2,1)+(1,2)\) (Proposition~\ref{prop:planes}(iii) and Lemma~\ref{lem:S5}(ii)). Its image is a nonzero rational sub-Hodge structure of \(\Vb\), whose complexification contains a line of type \((2,1)\) together with its complex conjugate of type \((1,2)\); so the image has dimension \(2\) and the map is an isomorphism.

The comparison isomorphism carries \(D_\xi\), \(\Vb\) and \(1-e_5\) to their \(\ell\)-adic counterparts (Proposition~\ref{prop:descent}(iii)), so \((1-e_5)\colon D_{\ell,\xi}\to V_{\flat,\ell}\) is an isomorphism. It is \(G_F\)-equivariant because \(D_{\ell,\xi}\) is \(G_F\)-stable and \(e_5\) commutes with \(G_F\). Composing its inverse with the isomorphism of Proposition~\ref{prop:planes}(iii) gives \(U^\perp_\ell\simeq V_{\flat,\ell}\).
\end{proof}

\subsection{The curve on a ruled surface}\label{subsec:ruled}

The plane \(\Vb\) lies in \(\ker e_5\), and \(\ker e_5\) is spanned by the Gysin images of ten elliptic ruled surfaces whose base is the curve \(C_c\).

\emph{The surfaces.} For \(i<j\) let \(S_{ij}\subset X_\varphi\) be the closure of the surface \(x_i+x_j=0\) in the torus. On it the two coordinates \(x_i,x_j\) cancel in both factors of \eqref{eq:torus}, and the remaining three coordinates \((x_k:x_l:x_m)\), in increasing order of the indices, satisfy
\begin{equation}\label{eq:plane_cubic}
 (x_k+x_l+x_m)(x_kx_l+x_lx_m+x_mx_k)=c\,x_kx_lx_m ,
\end{equation}
a plane cubic \(E_c\). The projection \((x_1:\cdots:x_5)\mapsto(x_k:x_l:x_m)\) is a rational map \(S_{ij}\dashrightarrow E_c\); its fibers are open subsets of rational curves, parametrized by the ratio of \(x_i\) to the remaining coordinates. All ten surfaces and maps are defined over \(\Q(c)=F\).

\emph{The Weierstrass model.} Write the cubic \eqref{eq:plane_cubic} in coordinates \((x_1,x_2,x_3)\) and put \(x_3=1\), \(u=x_1+x_2\), \(u'=x_1-x_2\) and \(u''=x_1x_2\). The equation becomes \((u+1)(u''+u)=c\,u''\), so
\[
 u''=\frac{u(u+1)}{c-1-u},\qquad
 u'^2=u^2-4u''=\frac{u\bigl(u^2-(c-5)u+4\bigr)}{u-(c-1)} .
\]
The substitution \(x=1-(c-1)/u\), \(y=(c-1)xu'/(2u)\), with inverse \(u=(c-1)/(1-x)\) and \(u'=2uy/((c-1)x)\), transforms this equation into \eqref{eq:ellcurve}; it is a birational map defined over \(F\), since \(c\ne1\). The Weierstrass discriminant of \eqref{eq:ellcurve} is
\[
 \Delta(C_c)=16c^2\bigl(b_c^2-4c\bigr)=c^2(c-1)^3(c-9),
\]
where the second equality is the polynomial identity \((c^2-6c-3)^2-64c=(c-1)^3(c-9)\). By \eqref{eq:norms}, \(C_c\) is smooth over \(F\) and the model \eqref{eq:ellcurve} has good reduction at every odd place of \(F\). For \(c=c_\pm\) one has \(b_c=(66c-1-6c-3)/4=15c-1=494\mp120d\), as in \cite[Remark~4.8]{Dummigan}. The change of variables identifies dense opens of the entire plane cubic and the smooth Weierstrass curve. Indeed \(x_3=0\) cuts out only the three points \(x_1x_2(x_1+x_2)=0\) on that line. In the affine chart, \(u=0\) forces \(x_1x_2=0\), and \(u=c-1\) would force \(c(c-1)=0\). Thus none of the excluded lines is a component. The smooth dense open makes the plane cubic geometrically integral (a plane hypersurface has no embedded components). Its arithmetic genus is one and its normalization has genus one, so the sum of its geometric singularity defects is zero. Hence \(E_c\) is smooth and the birational map extends to an isomorphism of smooth projective curves over \(F\). The point \((0,0)\) is a rational point of order two. The transposition \(x_1\leftrightarrow x_2\) fixes \(u,u''\) and changes the sign of \(u'\), so it acts on \(C_c\) as \(y\mapsto-y\), that is, as \(P\mapsto-P\). Since all transpositions of \(\mathfrak S_3\) are conjugate, \(\mathfrak S_3\) acts on \(H^1(C_c)\) through the sign character; this is the source of the signs in \cite[Lemma~5.10]{HV}. Put
\[
 \rho_C=H^1_{\et}(C_{c,\overline F},\Q_\ell)(-1).
\]

\emph{The Gysin maps.} Let \(\Gamma_{ij}\subset C_c\times X_\varphi\) be the closure of the graph of the rational map \(S_{ij}\dashrightarrow E_c\simeq C_c\), with its reduced structure; it is a surface defined over \(F\), independent of any choice of resolution. Its cycle class defines a correspondence
\[
 \gamma_{ij}=\Gamma_{ij*}\colon H^1(C_c)(-1)\longrightarrow H^3(X_\varphi),
\]
which is \(G_F\)-equivariant in the \(\ell\)-adic realization and a morphism of Hodge structures in the Betti realization. If \(\widetilde S_{ij}\to\Gamma_{ij}\) is a resolution, then \(\widetilde S_{ij}\to C_c\) is the morphism obtained by composing this resolution with the projection of the graph to \(C_c\), and \(\gamma_{ij}\) is the composite of the pullback \(H^1(C_c)\to H^1(\widetilde S_{ij})\) and the Gysin map of \(\widetilde S_{ij}\to X_\varphi\). The pullback is an isomorphism, since \(\widetilde S_{ij}\) is birational to \(C_c\times\PP^1\) and \(H^1\) is a birational invariant of smooth projective surfaces.

The transposition \((ij)\) maps \(S_{ij}\) to itself, as \(x_i\mapsto x_j=-x_i\), and fixes the base point \((x_k:x_l:x_m)\). Hence it maps \(\Gamma_{ij}\) to itself over the identity of \(C_c\), and \((ij)^*\circ\gamma_{ij}=\gamma_{ij}\). Since \(e_5(ij)^*=\sgn((ij))e_5=-e_5\),
\[
 e_5\gamma_{ij}=e_5(ij)^*\gamma_{ij}=-e_5\gamma_{ij},
\]
so \(e_5\) annihilates the image of every \(\gamma_{ij}\).

\begin{lem}\label{lem:characters}
Let \(\rho\) be a two-dimensional \(\ell\)-adic representation of \(G_F\) that is unramified outside a finite set of places, de Rham at the places above \(\ell\), and pure of odd weight \(w\): for all places \(v\) outside a finite set, the eigenvalues of \(\rho(\Fr_v)\) are algebraic numbers all of whose complex absolute values equal \(q_v^{w/2}\). Then \(\rho\) is absolutely irreducible.
\end{lem}

\begin{proof}
Suppose that \(\rho\otimes\overline\Q_\ell\) has a \(G_F\)-stable line. The set of such lines is the set of common fixed points of the elements \(\rho(\sigma)\) on \(\PP^1\), a nonempty Zariski-closed subset defined over \(\Q_\ell\); either it is finite, and then its points are defined over a finite extension \(E\) of \(\Q_\ell\), or it is all of \(\PP^1\), and then every line over \(\Q_\ell\) is stable. In both cases there is a stable line over a finite extension \(E\), with character \(\psi\colon G_F\to E^\times\). It is de Rham at the places above \(\ell\), since the de Rham representations are closed under subobjects, and unramified outside a finite set.

Enlarge \(E\) to contain the images of both embeddings of \(F\). Use the global Artin map sending a local uniformizer to arithmetic Frobenius on the maximal unramified quotient; we continue to write \(\Fr_v\) for geometric Frobenius when taking traces. Compose \(\psi\) with this Artin map. At the places \(w\mid\ell\) a de Rham, hence Hodge--Tate, character is locally algebraic \cite[Chapter~III and its Appendix]{Serre}: there are integers \(n_1,n_2\), one for each embedding \(\tau_1,\tau_2\colon F\hookrightarrow\overline\Q_\ell\), and an open subgroup \(\mathcal U_\ell\) of \(\prod_{w\mid\ell}\cO_{F_w}^\times\) on which \(\psi\) is \(u\mapsto\tau_1(u)^{n_1}\tau_2(u)^{n_2}\), with the convention for the sign fixed by the normalization of the Artin map. At a finite place \(w\nmid\ell\), the restriction of \(\psi\) to \(\cO_{F_w}^\times\) has finite image: the principal units form a pro-\(p\) group with \(p\ne\ell\), whose compact image has trivial valuation and lies in \(\mathcal O_E^\times\). The latter contains an open pro-\(\ell\) subgroup. Its intersection with the pro-\(p\) image is trivial, so the image is finite, and the quotient by the principal units is finite. This restriction is trivial at the unramified places. At the real places \(\psi\) is trivial on the connected component \(F_w^{\times,>0}\), because \(E^\times\) is totally disconnected.

Let \(\eta=(4+d)^2\). Since \((4+d)(4-d)=-1\), \(\eta\) is a totally positive unit of norm \(1\), its two conjugates are \(\eta\) and \(\eta^{-1}\), and it has infinite order. Choose an integer \(N\ge1\) such that \(\eta^N\in\mathcal U_\ell\) and \(\eta^N\) lies in the kernel of \(\psi\) on \(\cO_{F_w}^\times\) for each of the finitely many ramified places \(w\nmid\ell\). By global reciprocity \(\psi\) is trivial on \(F^\times\), so
\[
 1=\psi(\eta^N)=\tau_1(\eta)^{Nn_1}\tau_2(\eta)^{Nn_2}=\tau_1(\eta)^{N(n_1-n_2)} ,
\]
because all other local contributions are trivial and \(\tau_2(\eta)=\tau_1(\eta)^{-1}\). Since \(\eta\) is not a root of unity, \(n_1=n_2=:n\). The cyclotomic character \(\varepsilon_\ell\) is locally algebraic at \(\ell\) with both exponents equal to \(-1\) in the same convention, so \(\psi'=\psi\varepsilon_\ell^{\,n}\) is trivial on an open subgroup of \(\prod_{w\mid\ell}\cO_{F_w}^\times\), of finite order on every local unit group and trivial on the connected component at infinity. Hence \(\psi'\) factors through a ray class group of finite order, and \(\psi'(\Fr_v)\) is a root of unity for every unramified \(v\). Consequently \(\lvert\psi(\Fr_v)\rvert=\lvert\varepsilon_\ell(\Fr_v)\rvert^{-n}=q_v^{\,n}\) for every complex absolute value, with \(n\in\Z\). Purity of weight \(w\) requires \(q_v^{\,n}=q_v^{w/2}\) for infinitely many \(v\), which is impossible for odd \(w\).
\end{proof}

\begin{prop}\label{prop:gysin}
For \(\varphi\in\{\varphi_\pm\}\) and every \(\ell\), the images of the ten maps \(\gamma_{ij}\) span \(\ker(e_5)\subset H^3_{\et}(X_{\varphi,\overline F},\Q_\ell)\), and
\[
 \gamma_{12}\oplus\gamma_{13}\oplus\gamma_{14}\oplus\gamma_{15}\colon\rho_C^{\oplus4}\longrightarrow\ker(e_5)
\]
is a \(G_F\)-equivariant isomorphism.
\end{prop}

\begin{proof}
By Lemma~\ref{lem:S5}(ii), \(\ker e_5=(1-e_5)H^3\) has dimension \(12-4=8\), and by the computation before Lemma~\ref{lem:characters} it contains the images of all \(\gamma_{ij}\). It therefore suffices to show that the map in the statement is injective, and by comparison this may be checked in Betti cohomology.

Hulek and Verrill use the model with the thirty boundary nodes resolved by the small resolution and with any torus nodes blown up \cite[Definition~3.18, Definition~5.7 and proof of Lemma~5.8]{HV}. Here the torus is smooth by Lemma~\ref{lem:model}, so these cycles lie on \(X_\varphi\). Under Poincaré duality the swept-out homology classes of \cite[Definition~5.7]{HV} are the images of the corresponding classes of the elliptic curve under the graph correspondences above: pulling back a class replaces its dual one-cycle by the ruled surface above that cycle, and pushforward maps it into the threefold. The coordinate ordering on each complementary triple gives the common identification with \(E_c\). The smoothness condition on the elliptic curve in \cite[Lemma~5.8]{HV} follows from \(c(c-1)(c-9)\ne0\). The signed exclusions in \cite[Lemma~5.10]{HV} become \(\pm1\pm1\pm\sqrt c\notin\{1,3\}\). Equality would force \(\sqrt c\in\{\pm1,\pm3,\pm5\}\), which is excluded for both quadratic fibers. Fix a symplectic basis of \(H^1(C_c)\), with pairing matrix \(J=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)\). By \cite[Lemma~5.8]{HV}, the pairing on the image of \(\gamma_{ij}\) is \(-2J\) in this basis; the factor \(-2\) is the degree of the normal bundle on a fiber of the ruling, by adjunction on a ruled surface in a Calabi--Yau threefold. By \cite[Lemma~5.10]{HV}, for two pairs sharing one index the cross pairing is \(\pm J\), the sign being that of a permutation of the coordinates relating the two parametrizations. The four pairs \(\{1,j\}\), \(2\le j\le5\), pairwise share the index \(1\), so in the bases above the Gram matrix of the eight classes is \(M\otimes J\), where \(M\) is the symmetric \(4\times4\) integer matrix with diagonal entries \(-2\) and off-diagonal entries \(\pm1\). Modulo \(2\), \(M\) is congruent to the integer matrix \(\mathbf{1}\mathbf{1}^{\mathsf t}-I_4\), where \(\mathbf{1}=(1,1,1,1)^{\mathsf t}\). This integer matrix has eigenvalues \(3,-1,-1,-1\), hence determinant \(-3\equiv1\pmod2\). Hence \(\det M\) is odd, in particular nonzero, whatever the signs are. Since \(\det(M\otimes J)=(\det M)^2(\det J)^4\neq0\), the Gram matrix is nondegenerate and the eight classes are linearly independent. This is the rank-eight statement of \cite[Corollary~5.11(i)]{HV}, which applies because \(c\neq0,1,9\).

The map in the statement is thus an injective \(G_F\)-equivariant map between spaces of dimension \(8\), hence an isomorphism onto \(\ker e_5\), and \(\ker e_5\) is spanned by the images of the \(\gamma_{1j}\), so a fortiori by those of all \(\gamma_{ij}\).
\end{proof}

With the three complementary coordinates in increasing order, the two base triples on \(S_{1j}\cap S_{1k}\) agree after identifying \(x_j=x_k=-x_1\). Replacing index \(j\) by \(k\) for \(j<k\) moves that coordinate past \(k-j-1\) other indices, so the permutation sign in \cite[Lemma~5.10]{HV} is \((-1)^{k-j-1}=(-1)^{j+k+1}\). Multiplying the basis of the \(j\)th surface by \((-1)^j\) conjugates \(M\) to the matrix with diagonal \(-2\) and off-diagonal entries \(-1\), whose eigenvalues are \(-5,-1,-1,-1\). The parity argument above shows that the conclusion does not depend on this sign convention: over all \(2^6\) choices of signs, \(\det M\in\{-27,-3,5\}\).

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Fix \(\varphi\in\{\varphi_\pm\}\) and \(\ell\). The representation \(\rho_C\) is pure of weight \(3\), unramified outside the places above \(2\ell\) and de Rham at the places above \(\ell\) \cite[Corollary~1.8]{Scholze}, so it is absolutely irreducible by Lemma~\ref{lem:characters}. By Proposition~\ref{prop:gysin}, \(\ker e_5\simeq\rho_C^{\oplus4}\), which is semisimple and isotypic. The plane \(V_{\flat,\ell}=(1-e_5)V_\ell\) is a \(G_F\)-stable subspace of \(\ker e_5\). A subrepresentation of a semisimple representation is semisimple, and by the Jordan--Hölder theorem its irreducible constituents are isomorphic to \(\rho_C\); since \(\dim V_{\flat,\ell}=2\), one has \(V_{\flat,\ell}\simeq\rho_C\). By Proposition~\ref{prop:projection}, \(U^\perp_\ell\simeq V_{\flat,\ell}\simeq\rho_C\); the Hodge--Tate weights of this plane are \(\{1,2\}\) at both embeddings, since \(H^1(C_c)\) has weights \(0,1\) and twisting by \((-1)\) adds one. The complementary plane has weights \(\{0,3\}\) by additivity and the four Hodge numbers of the quotient. Finally
\[
 H^3_{\et}(X_{\varphi,\overline F},\Q_\ell)=\HY\oplus\ker e_5=U_\ell\oplus U^\perp_\ell\oplus\ker e_5
 \simeq U_\ell\oplus\rho_C^{\oplus5},
\]
by Proposition~\ref{prop:planes}(ii) and Proposition~\ref{prop:gysin}. The four copies in \(\ker e_5\) are spanned by the Gysin images, and the fifth is \(U^\perp_\ell\subset\HY=\varpi^*H^3(Y_\varphi)\) by Lemma~\ref{lem:S5}(iii).
\end{proof}

\begin{cor}\label{cor:HT}
For \(\varphi\in\{\varphi_\pm\}\) and every \(\ell\), the planes \(U_\ell\) and \(U^\perp_\ell\) are absolutely irreducible. At each embedding \(F\hookrightarrow\overline\Q_\ell\), the labeled Hodge--Tate weights of \(U^\perp_\ell\) are \(\{1,2\}\) and those of \(U_\ell\) are \(\{0,3\}\).
\end{cor}

\begin{proof}
The plane \(U^\perp_\ell\simeq\rho_C\) is absolutely irreducible by the proof of Theorem~\ref{thm:B}. The plane \(U_\ell\) is a \(G_F\)-stable summand of \(H^3\) of the smooth projective variety \(X_\varphi\), which has good reduction outside the places above \(2\). Hence it is unramified outside the places above \(2\ell\), pure of weight \(3\) by \cite{Deligne}, and de Rham at the places above \(\ell\) by \cite[Corollary~1.8]{Scholze}, since subrepresentations of de Rham representations are de Rham. Lemma~\ref{lem:characters} applies to it.

At an embedding of \(F\) into \(\overline\Q_\ell\), the Hodge--Tate weights of \(H^3(Y_\varphi)\) are the integers \(p\) with \(h^{p,3-p}(Y_\varphi)\neq0\), counted with multiplicity; by Lemma~\ref{lem:S5}(ii) and (iii) they are \(0,1,2,3\), each once. The weights of \(\rho_C=H^1(C_c)(-1)\) are \(\{0,1\}+1=\{1,2\}\). Since \(\HY=U_\ell\oplus U^\perp_\ell\) and Hodge--Tate weights are additive in direct sums, the weights of \(U_\ell\) are \(\{0,3\}\).
\end{proof}

\section{The two Livné comparisons}\label{sec:livne}

The comparison with the modular forms is made first at \(\ell=2\) and \(\varphi=\varphi_+\), for the two pairs of representations over \(L_2\)
\[
 \left(U_{2,\varphi_+},\,\rho_{f,2}|_{G_F}\right),\qquad
 \left(H^1_{\et}(C_{c_+,\overline F},\Q_2),\,\rho_{g,2}|_{G_F}\right).
\]
We state the criterion, describe the multiquadratic test field and verify the residual condition on the geometric side; the modular side of the residual condition is Proposition~\ref{prop:residual-mod}.

\subsection{The criterion}\label{subsec:criterion}

The Faltings--Serre--Livné criterion compares two \(2\)-adic representations whose residual traces vanish by checking traces at finitely many Frobenius elements.

For a number field \(K\) and a finite set \(S\) of places of \(K\), let \(K_S\) be the compositum of all quadratic extensions of \(K\) unramified outside \(S\). A subset \(T\) of a finite-dimensional \(\F_2\)-vector space \(\mathcal V\) is \emph{non-cubic} if every homogeneous cubic polynomial over \(\F_2\) that vanishes on \(T\) vanishes as a function on \(\mathcal V\). The criterion \cite[Theorem~4.3]{Livne} (see also \cite[Theorem~10.1]{SW}) states:

\begin{enumerate}
\item[(L)] Let \(E\) be a finite extension of \(\Q_2\) with maximal ideal \(\mathfrak m\), and let \(\rho_1,\rho_2\colon G_K\to\mathrm{GL}_2(E)\) be continuous representations unramified outside \(S\). Suppose that \(\Tr\rho_1\equiv\Tr\rho_2\equiv0\) and \(\det\rho_1\equiv\det\rho_2\) modulo \(\mathfrak m\). If there is a set \(T\) of places of \(K\) outside \(S\) whose Frobenius elements have non-cubic image in \(\Gal(K_S/K)\), and such that \(\Tr\rho_1(\Fr_t)=\Tr\rho_2(\Fr_t)\) and \(\det\rho_1(\Fr_t)=\det\rho_2(\Fr_t)\) for all \(t\in T\), then \(\rho_1\) and \(\rho_2\) have isomorphic semisimplifications.
\end{enumerate}

The whole group is non-cubic. Including the real places in \(S\) can only enlarge \(K_S\); a set that is non-cubic in a group remains non-cubic in every quotient, because a cubic function on the quotient pulls back to a cubic function on the group. So the criterion may be applied with the real places included in \(S\).

For the two pairs above take \(K=F\), \(E=L_2\) and
\[
 S=\{\mathfrak p_2,\mathfrak p_2',\mathfrak p_{17}\}\cup\{\text{the two real places of }F\}.
\]
The two primes above \(2\) are distinct, since \(\cO_F=\Z[(1+d)/2]\) and the minimal polynomial \(t^2-t-4\) of \((1+d)/2\) is \(t(t+1)\) modulo \(2\); the prime \(\mathfrak p_{17}=(d)\) is ramified over \(\Q\). The geometric representations are unramified outside \(S\): \(U_{2,\varphi_+}\subset H^3(X_{\varphi_+})\) by Lemma~\ref{lem:model} and smooth and proper base change, and \(H^1(C_{c_+})\) because \eqref{eq:ellcurve} has good reduction at every odd place. The modular representations \(\rho_{f,2}\) and \(\rho_{g,2}\) are unramified outside \(2\) and \(17\) by \eqref{eq:heckepoly}. The determinants agree as characters of \(G_F\): \(\det U_{2,\varphi_+}=\Q_2(-3)\) by Proposition~\ref{prop:planes}(ii) and \(\det H^1(C_{c_+})=\Q_2(-1)\) by the Weil pairing, while \(\det\rho_{f,2}=\chi\,\Q_2(-3)\) and \(\det\rho_{g,2}=\chi\,\Q_2(-1)\) by \eqref{eq:heckepoly} and \(\chi|_{G_F}=1\). In particular the determinant conditions of (L) hold on all of \(G_F\), and the remaining conditions are the residual traces and the exact traces on a non-cubic set.

\subsection{The multiquadratic test extension}\label{subsec:kummer}

The field \(F_S\) is described by an explicit Kummer basis, and the Frobenius vector of a split prime is read off from Legendre symbols.

\begin{lem}\label{lem:kummer}
The maximal elementary abelian \(2\)-extension \(F_S/F\) unramified outside \(S\) has Kummer basis
\begin{equation}\label{eq:kummer}
 -1,\qquad 4+d,\qquad \frac{5+d}{2},\qquad \frac{5-d}{2},\qquad d ,
\end{equation}
that is, \(F_S\) is generated over \(F\) by the square roots of these five elements and \(\Gal(F_S/F)\simeq\F_2^5\).
\end{lem}

\begin{proof}
\emph{Class group and \(S\)-units.} The Minkowski bound of \(F\) is \(\sqrt{17}/2<3\), so every ideal class contains an integral ideal of norm at most \(2\). Since \(17\equiv1\pmod8\), the prime \(2\) splits, and the conjugate integers \(\pi_2=(5+d)/2\) and \(\pi_2'=(5-d)/2\) have norm \((25-17)/4=2\). Their sum is \(5\), so they do not lie in a common prime above \(2\), and they generate the two primes above \(2\). Hence the class group is trivial. The element \(d\) generates \(\mathfrak p_{17}\), because \((d)^2=(17)=\mathfrak p_{17}^2\). The unit \(\varepsilon=4+d\) has norm \(-1\). To see that it is the least unit greater than one in the embedding \(d>0\), take \(1<u=(a+bd)/2\le\varepsilon\). Its conjugate is \(\Nm(u)/u\), so \(0<b=(u-\Nm(u)/u)/d\le(\varepsilon+\varepsilon^{-1})/d=2\). When \(b=1\), neither \(17+4\) nor \(17-4\) is a square. When \(b=2\), only \(68-4=64\) is a square, giving \(u=4+d\). Dirichlet's unit theorem now gives \(\mathcal O_F^\times=\langle-1,\varepsilon\rangle\). By Dirichlet's \(S\)-unit theorem, \(\cO_{F,S}^\times\simeq\{\pm1\}\times\Z^{4}\), since \(\#S=5\). Every \(S\)-unit divided by a suitable product of powers of \(\pi_2,\pi_2',d\) is a unit, so \(\cO_{F,S}^\times=\langle-1,\varepsilon,\pi_2,\pi_2',d\rangle\), and \(\cO_{F,S}^\times/(\cO_{F,S}^\times)^2\simeq\F_2^5\) with basis \eqref{eq:kummer}.

\emph{Kummer theory.} Elementary abelian \(2\)-extensions of \(F\) correspond to subgroups of \(F^\times/F^{\times2}\). For \(a\in F^\times\) and a finite place \(v\notin S\), which is odd, the extension \(F_v(\sqrt a)/F_v\) is unramified if and only if \(v(a)\) is even: an odd valuation gives a ramified extension, and an even valuation allows one to divide by a square and reduce to a unit, whose square root generates an unramified or split extension. Since all places above \(2\) and both real places lie in \(S\), the Kummer group of \(F_S\) is \(\{a\in F^\times/F^{\times2}:v(a)\equiv0\bmod2\text{ for all }v\notin S\}\). As the class group is trivial, the ideal of such an \(a\) is the product of a square \((\beta)^2\) and of primes in \(S\), so \(a\beta^{-2}\in\cO_{F,S}^\times\). An \(S\)-unit that is a square in \(F\) is the square of an \(S\)-unit. Hence the Kummer group is \(\cO_{F,S}^\times/(\cO_{F,S}^\times)^2\), with basis \eqref{eq:kummer}, and \(\Gal(F_S/F)\simeq\Hom(\F_2^5,\{\pm1\})\simeq\F_2^5\).
\end{proof}

For an odd rational prime \(p\nmid34\) split in \(F\), choose \(r\in\F_p\) with \(r^2=17\). It defines the degree-one prime \(\mathfrak p=(p,d-r)\), with \(\kappa(\mathfrak p)=\F_p\) and \(d\mapsto r\). The five elements \eqref{eq:kummer} reduce to \(-1,\ 4+r,\ (5+r)/2,\ (5-r)/2,\ r\), which are nonzero: \(4+r=0\) would give \(16=17\), \((5\pm r)/2=0\) would give \(25=17\), and \(r=0\) would give \(p=17\). By Euler's criterion, \(\Fr_{\mathfrak p}\) acts on the square root of an element by the Legendre symbol of its reduction. Recording \(0\) for \(+1\) and \(1\) for \(-1\) gives the \emph{Frobenius vector} of \(\mathfrak p\) in \(\F_2^5=\Gal(F_S/F)\). Geometric and arithmetic Frobenius give the same vector, because the group has exponent two. Appendix~\ref{app:data} lists one such prime for every vector, so the test set \(T\) of these \(32\) primes is non-cubic. Prime ideals of degree one suffice for (L), even though its conclusion is an isomorphism on the whole of \(G_F\).

\subsection{Residual traces on the geometric side}\label{subsec:residual-geom}

The traces of Frobenius on the geometric representations are even, because the reductions of the cover carry a free involution and the elliptic curve has a rational point of order two. For a finite place \(v\) of \(F\) not above \(2\) put
\[
 a_v(X)=\Tr\bigl(\Fr_v\mid H^3(X_\varphi)\bigr),\quad
 a_v(C)=q_v+1-\#C_c(\kappa(v)),\quad
 a_v(U)=a_v(X)-5q_v\,a_v(C) .
\]

\begin{prop}\label{prop:residual-geom}
Let \(\varphi\in\{\varphi_\pm\}\) and let \(v\) be a finite place of \(F\) not above \(2\).
\begin{enumerate}
\item[(i)] \(a_v(X)\), \(a_v(C)\) and \(a_v(U)\) are even integers.
\item[(ii)] For every \(\ell\) with \(v\nmid\ell\), \(\Tr(\Fr_v\mid H^1(C_c))=a_v(C)\) and \(\Tr(\Fr_v\mid U_{\ell,\varphi})=a_v(U)\).
\item[(iii)] The traces of \(U_{2,\varphi}\) and of \(H^1_{\et}(C_{c,\overline F},\Q_2)\) take values in \(2\Z_2\) on all of \(G_F\).
\end{enumerate}
\end{prop}

\begin{proof}
By Lemma~\ref{lem:action}(iii) the involution \(\iota\) of \(\mathcal X_{\kappa(v)}\) is defined over \(\kappa(v)\) and has no fixed points, so it acts freely on \(\mathcal X(\kappa(v))\) and \(\#\mathcal X(\kappa(v))\) is even. By \eqref{eq:lefschetz}, \(a_v(X)=1+q_v^3+45(q_v+q_v^2)-\#\mathcal X(\kappa(v))\). Since \(q_v\) is odd, \(1+q_v^3+45q_v+45q_v^2\equiv1+1+1+1\equiv0\pmod2\), so \(a_v(X)\) is even. The curve \(C_c\) has good reduction at \(v\), and the reduction of \((0,0)\) is a point of order two, so \(\#C_c(\kappa(v))\) is even and \(a_v(C)\equiv q_v+1\equiv0\pmod2\). Hence \(a_v(U)\) is even. This proves (i).

For (ii), the first equality is the trace formula for an elliptic curve with good reduction. By Theorem~\ref{thm:B}, \(H^3(X_\varphi)\simeq U_{\ell,\varphi}\oplus\rho_C^{\oplus5}\), and \(\Fr_v\) acts on \(\rho_C=H^1(C_c)(-1)\) with trace \(q_va_v(C)\). Hence the trace on \(U_{\ell,\varphi}\) is \(a_v(X)-5q_va_v(C)=a_v(U)\).

For (iii), the function \(\sigma\mapsto\Tr\rho(\sigma)\bmod 2\Z_2\) is a continuous class function on \(G_F\) for both representations. It vanishes on \(\Fr_v\) for every odd place \(v\) by (i) and (ii), and the union of the conjugacy classes of these Frobenius elements is dense in \(G_F\) by the Chebotarev density theorem. Hence it vanishes identically.
\end{proof}

\section{Exact trace formulas on the geometric side}\label{sec:counts}

We derive closed formulas for \(a_v(X)\), \(a_v(C)\) and \(a_v(U)\) in terms of a sum of a quadratic character over a three-dimensional torus. Throughout, \(\kappa=\F_q\) is a finite field of odd characteristic, \(c\in\F_q\) satisfies \(c(c-1)(c-9)(c-25)\ne0\), \(\lambda_q\) is the quadratic character of \(\F_q^\times\) extended by \(\lambda_q(0)=0\), and \(\overline{\mathcal X}\) and \(\mathcal X\) denote the nodal closure and its small resolution over \(\F_q\) given by the equations of Section~\ref{subsec:charts}. For the reduction of \(X_\varphi\) at a finite place \(v\nmid2\) one takes \(\F_q=\kappa(v)\) and \(c\) the reduction of \(\varphi^{-1}\); at a degree-one prime \(\mathfrak p=(p,d-r)\) and \(\varphi=\varphi_+\) this is \(c=33-8r\in\F_p\) and \(b_c=494-120r\in\F_p\).

\subsection{The torus count}\label{subsec:toruscount}

On the torus the fifth coordinate satisfies a quadratic equation over the first four, and the count reduces to a character sum.

Put
\begin{equation}\label{eq:sp}
 \Sigma_q(c)=\sum_{x_2,x_3,x_4\in\F_q^\times}
 \lambda_q\!\Bigl(\bigl((1+x_2+x_3+x_4)(1+x_2^{-1}+x_3^{-1}+x_4^{-1})-1-c\bigr)^2-4c\Bigr).
\end{equation}

\begin{prop}\label{prop:torus}
The torus of \(\overline{\mathcal X}\) has \((q-1)^3+\Sigma_q(c)-2(q^2-3q+3)\) points over \(\F_q\).
\end{prop}

\begin{proof}
Normalize \(x_1=1\), so that the points of the projective torus are the tuples \((x_2,x_3,x_4,x_5)\in(\F_q^\times)^4\). Put
\[
 s_+=1+x_2+x_3+x_4,\qquad s_-=1+x_2^{-1}+x_3^{-1}+x_4^{-1},\qquad m=s_+s_- .
\]
Then \(\sigma_+\sigma_-=(s_++x_5)(s_-+x_5^{-1})=m+1+s_+x_5^{-1}+s_-x_5\), and multiplying \eqref{eq:torus} by \(x_5\) gives
\[
 s_-x_5^2+(m+1-c)x_5+s_+=0 .
\]
Its discriminant is \((m+1-c)^2-4s_+s_-=(m+1-c)^2-4m=(m-1-c)^2-4c\). Fix \((x_2,x_3,x_4)\) and count the nonzero roots \(x_5\).
\begin{enumerate}
\item[(a)] If \(s_+s_-\ne0\), the equation is quadratic with nonzero constant term, and it has \(1+\lambda_q\bigl((m-1-c)^2-4c\bigr)\) roots, all nonzero.
\item[(b)] If \(s_+=0\ne s_-\), the equation is \(x_5(s_-x_5+1-c)=0\), with exactly one nonzero root because \(c\ne1\).
\item[(c)] If \(s_-=0\ne s_+\), the equation is \((1-c)x_5+s_+=0\), with exactly one root, which is nonzero.
\item[(d)] If \(s_+=s_-=0\), the equation is \((1-c)x_5=0\), with no nonzero root.
\end{enumerate}
In cases (b)--(d) one has \(m=0\) and \((m-1-c)^2-4c=(1-c)^2\ne0\), so \(1+\lambda_q(\cdots)=2\). Hence in every case the number of nonzero roots is \(1+\lambda_q\bigl((m-1-c)^2-4c\bigr)-\mathbf 1_{s_+=0}-\mathbf 1_{s_-=0}\).

The number of triples with \(s_+=0\) is \(q^2-3q+3\): choose \(x_2,x_3\in\F_q^\times\) with \(x_2+x_3\ne-1\), so that \(x_4=-1-x_2-x_3\ne0\); there are \((q-1)^2\) pairs, and \(q-2\) of them satisfy \(x_2+x_3=-1\), namely those with \(x_2\ne-1\). The inversion \(x_j\mapsto x_j^{-1}\) is a bijection between the triples with \(s_+=0\) and those with \(s_-=0\). Summing over the \((q-1)^3\) triples gives the formula.
\end{proof}

\subsection{The boundary count and the resolved cover}\label{subsec:boundary}

On the boundary the equation says that the sum of the first block or the inverse sum of the last block vanishes, and the count is a sum over ordered set partitions. For a block of size \(k\ge1\) put
\[
 N^\times_k=(q-1)^{k-1},\qquad N^0_k=\frac{(q-1)^{k-1}+(-1)^k}{q} .
\]

\begin{prop}\label{prop:boundary}
The following counts are for the field \(\F_q\).
\begin{enumerate}
\item[(i)] \(N^\times_k\) is the number of points of \(\mathbb G_m^k/\mathbb G_m\) over \(\F_q\), and \(N^0_k\) is the number of those whose coordinates have sum zero; the same number have inverse coordinates of sum zero. In particular \(N^0_1=0\), \(N^0_2=1\), \(N^0_3=q-2\) and \(N^0_4=q^2-3q+3\).
\item[(ii)] The orbit \(O(I_0|\cdots|I_\nu)\), \(\nu\ge1\), with block sizes \(k_0,\dots,k_\nu\), contains
\begin{equation}\label{eq:boundary}
 \Bigl(\prod_{i=1}^{\nu-1}N^\times_{k_i}\Bigr)
 \bigl(N^\times_{k_0}N^0_{k_\nu}+N^0_{k_0}N^\times_{k_\nu}-N^0_{k_0}N^0_{k_\nu}\bigr)
\end{equation}
points of \(\overline{\mathcal X}\).
\item[(iii)] The boundary of \(\overline{\mathcal X}\) has \(50q^2+10q+20\) points over \(\F_q\), and the boundary of \(\mathcal X\) has \(50q^2+40q+20\).
\end{enumerate}
\end{prop}

\begin{proof}
(i) The first count is clear. Let \(\widetilde N^0_k\) be the number of \((u_1,\dots,u_k)\in(\F_q^\times)^k\) with \(\sum u_i=0\). For a nontrivial additive character \(\psi\) of \(\F_q\), orthogonality gives
\[
 q\widetilde N^0_k=\sum_{a\in\F_q}\Bigl(\sum_{u\in\F_q^\times}\psi(au)\Bigr)^k=(q-1)^k+(q-1)(-1)^k ,
\]
since the inner sum is \(q-1\) for \(a=0\) and \(-1\) otherwise. Scaling acts freely on these tuples, so \(N^0_k=\widetilde N^0_k/(q-1)\). Inversion of the coordinates is a bijection of \(\mathbb G_m^k/\mathbb G_m\), which gives the second assertion. The four values follow by substitution.

(ii) On the orbit \(P=0\), so by the end of Section~\ref{subsec:charts} the points of \(\overline{\mathcal X}\) are those where the coordinates of the first block have sum zero or the inverse coordinates of the last block have sum zero. The middle blocks are unconstrained. Inclusion and exclusion give \eqref{eq:boundary}.

(iii) The number of ordered partitions with block sizes \(k_0,\dots,k_\nu\) is \(5!/(k_0!\cdots k_\nu!)\). Since \(N^0_1=0\), a type contributes only if an extreme block has size at least two.
For \(\nu=1\), the types \((1,4)\) and \((4,1)\) contribute \(5N^0_4\) each, and the types \((2,3)\) and \((3,2)\) contribute \(10(N^\times_2N^0_3+N^0_2N^\times_3-N^0_2N^0_3)\) each, so the total is
\[
 10(q^2-3q+3)+20\bigl((q-1)(q-2)+(q-1)^2-(q-2)\bigr)=50q^2-150q+130 .
\]
For \(\nu=2\), the types \((1,1,3)\) and \((3,1,1)\) contribute \(20N^0_3\) each and \((1,3,1)\) contributes zero; the types \((1,2,2)\) and \((2,2,1)\) contribute \(30N^\times_2N^0_2=30(q-1)\) each; the type \((2,1,2)\) contributes \(30\bigl(2N^\times_2N^0_2-(N^0_2)^2\bigr)=30(2q-3)\). The total is \(40(q-2)+60(q-1)+30(2q-3)=160q-230\).
For \(\nu=3\), the sizes are a permutation of \((2,1,1,1)\), and only the \(60+60\) ordered partitions whose block of size two is extreme contribute, with \(N^0_2=1\) each; the total is \(120\).
For \(\nu=4\) all blocks have size one and the contribution is zero.
Adding gives \(50q^2+10q+20\). By Lemma~\ref{lem:model} the thirty nodes are rational points of the boundary, and the small resolution replaces each of them by a projective line, adding \(30q\) points and leaving the rest of the boundary unchanged. This gives \(50q^2+40q+20\).
\end{proof}

\subsection{The trace formulas}\label{subsec:traceformulas}

The two counts and the Lefschetz formula give the exact traces used in the comparison.

\begin{prop}\label{prop:trace}
With the notation above,
\begin{equation}\label{eq:coverpoints}
 \#\mathcal X(\F_q)=\Sigma_q(c)+(q-1)^3+48q^2+46q+14,
\end{equation}
and if \(\F_q=\kappa(v)\) for a finite place \(v\nmid2\) of \(F\), then
\begin{equation}\label{eq:exacttraces}
\begin{split}
 a_v(X)&=-\Sigma_q(c)-4q-12,\qquad
 a_v(C)=-\sum_{x\in\F_q}\lambda_q\bigl(x(x^2+b_cx+c)\bigr),\\
 a_v(U)&=a_v(X)-5q\,a_v(C).
\end{split}
\end{equation}
\end{prop}

\begin{proof}
Adding Proposition~\ref{prop:torus} and Proposition~\ref{prop:boundary}(iii) gives \((q-1)^3+\Sigma_q(c)-2(q^2-3q+3)+50q^2+40q+20\), which is \eqref{eq:coverpoints}. Substituting it in \eqref{eq:lefschetz},
\[
 a_v(X)=1+q^3+45(q+q^2)-\Sigma_q(c)-(q^3-3q^2+3q-1)-48q^2-46q-14=-\Sigma_q(c)-4q-12 .
\]
For the curve, the affine points of \eqref{eq:ellcurve} over \(\F_q\) number \(\sum_x\bigl(1+\lambda_q(x(x^2+b_cx+c))\bigr)\), and there is one point at infinity, so \(a_v(C)=q+1-\#C_c(\F_q)\) has the stated value. The last formula is the definition.
\end{proof}

For example, at \(p=13\), \(r=2\) one has \(c=4\) and \(b_c=7\) in \(\F_{13}\), and \(\Sigma_{13}(4)=-152\). The curve has \(12\) points, so \(a_{\mathfrak p}(C)=2\), \(a_{\mathfrak p}(X)=152-52-12=88\) and \(a_{\mathfrak p}(U)=88-5\cdot13\cdot2=-42\). The direct enumeration of the four-dimensional torus at \(p=13\) and \(p=19\), and the chart-by-chart enumeration of \(\overline{\mathcal X}\) over \(\F_7\), \(\F_{11}\), \(\F_{13}\) and \(\F_{19}\), in the companion archive, confirm Propositions~\ref{prop:torus} and~\ref{prop:boundary} and the count of thirty nodes.

\section{The modular coefficients independently of the counts}\label{sec:forms}

We prove the residual congruences of \(f\) and \(g\) and express their Hecke eigenvalues at all split primes through Eisenstein series. The inputs are the coefficient formulas of Eisenstein series and the initial \(Q\)-expansions of \(f\) and \(g\); no point count is used.

\subsection{Eisenstein series and Sturm bounds}\label{subsec:eisenstein}

Let \(Q=e^{2\pi iz}\) for \(z\) in the upper half plane, and write \([Q^n]h\) for the \(n\)th coefficient of a \(Q\)-expansion \(h\). For \(k\in\{2,4\}\) let \(\Eis{k}{\one,\chi}\) and \(\Eis{k}{\chi,\one}\) be the Eisenstein series in \(\mathcal M_k(\Gamma_0(17),\chi)\) with
\[
 [Q^n]\Eis{k}{\one,\chi}=\sum_{\delta\mid n}\chi(\delta)\delta^{k-1},\qquad
 [Q^n]\Eis{k}{\chi,\one}=\sum_{\delta\mid n}\chi(n/\delta)\delta^{k-1}\qquad(n\ge1),
\]
and constant terms \([Q^0]\Eis{k}{\chi,\one}=0\) and \([Q^0]\Eis{k}{\one,\chi}=-B_{k,\chi}/(2k)\) \cite[Theorem~4.5.1, Theorem~4.6.2 and \S4.7]{DS}, where our series are half the Fourier normalization used there and
\[
 B_{k,\chi}=17^{k-1}\sum_{a=1}^{17}\chi(a)B_k(a/17),\qquad
 B_2(X)=X^2-X+\tfrac16,\quad B_4(X)=X^4-2X^3+X^2-\tfrac1{30},
\]
is the generalized Bernoulli number. One finds \(B_{2,\chi}=8\) and \(B_{4,\chi}=-656\), so \([Q^0]\Eis{2}{\one,\chi}=-2\) and \([Q^0]\Eis{4}{\one,\chi}=82\). These series exist because \(\chi\) is even and \(k\) is even; for \(k=2\) they are holomorphic modular forms because \(\chi\) is nontrivial. For \(m\in\{2,17,34\}\) let
\[
 E_2(z)=1-24\sum_{n\ge1}\Bigl(\sum_{\delta\mid n}\delta\Bigr)Q^n,\qquad
 E_2^{(m)}(z)=E_2(z)-mE_2(mz).
\]
The nonholomorphic correction terms of \(E_2(z)\) and \(mE_2(mz)\) cancel, and \(E_2^{(m)}\) is a holomorphic modular form of weight two on \(\Gamma_0(m)\) \cite[Exercise~1.2.8(e) and (4.25)]{DS}, with constant term \(1-m\); in particular \([Q^0]E_2^{(2)}=-1\). The forms \(h(2z)\) with \(h\in\mathcal M_k(\Gamma_0(17),\chi)\) lie in \(\mathcal M_k(\Gamma_0(34),\chi)\). The index of \(\Gamma_0(34)\) in \(\mathrm{SL}_2(\Z)\) is \(34(1+\frac12)(1+\frac1{17})=54\), so the Sturm bounds \(54k/12\) are \(9\) for \(k=2\) and \(18\) for \(k=4\).

\begin{lem}\label{lem:sturm}
Let \(k\in\{2,4\}\), let \(\cO\) be the ring of integers of a number field, and let \(\mathfrak l\) be either a prime ideal of \(\cO\) or the zero ideal. If \(h\in\mathcal M_k(\Gamma_0(34),\chi)\) has all coefficients in \(\cO\) and \([Q^n]h\in\mathfrak l\) for \(0\le n\le 54k/12\), then \([Q^n]h\in\mathfrak l\) for all \(n\).
\end{lem}

\begin{proof}
Since \(\chi^2=1\), the square \(h^2\) lies in \(\mathcal M_{2k}(\Gamma_0(34))\), with coefficients in \(\cO\). Let \(\bar h\) be the reduction of the \(Q\)-expansion of \(h\) in \((\cO/\mathfrak l)[[Q]]\). By hypothesis \(\bar h\) has order greater than \(54k/12\) at \(Q=0\), so \(\bar h^2\) has order greater than \(2k\cdot54/12\), the Sturm bound for weight \(2k\) on \(\Gamma_0(34)\). Sturm's theorem \cite{Sturm} gives \(\bar h^2=0\); for \(\mathfrak l=0\) this is the valence formula for \(\Gamma_0(34)\). Since \(\cO/\mathfrak l\) is a field when \(\mathfrak l\) is a nonzero prime and a domain when \(\mathfrak l=0\), the ring \((\cO/\mathfrak l)[[Q]]\) is a domain and \(\bar h=0\).
\end{proof}

\subsection{Residual modular traces}\label{subsec:parmod}

The two newforms are congruent to Eisenstein series modulo the primes above \(2\), which gives the residual condition of (L) on the modular side.

\begin{prop}\label{prop:residual-mod}
The Fourier coefficients of \(f\) and \(g\) satisfy the following congruences.
\begin{enumerate}
\item[(i)] \(f\equiv\Eis{4}{\one,\chi}(z)-\Eis{4}{\one,\chi}(2z)\pmod{1+i}\), coefficientwise in \(\Z[i]\).
\item[(ii)] \(g\equiv\Eis{2}{\one,\chi}\pmod{\sqrt{-2}}\), coefficientwise in \(\Z[\sqrt{-2}]\).
\item[(iii)] For every prime \(p\nmid34\), \(a_p(f)\in(1+i)\) and \(a_p(g)\in(\sqrt{-2})\). Consequently \(\Tr\rho_{f,2}\) and \(\Tr\rho_{g,2}\) vanish modulo the maximal ideal of \(L_2\) on \(G_\Q\), and a fortiori on \(G_F\).
\end{enumerate}
\end{prop}

\begin{proof}
For \(n\ge1\) and \(k\in\{2,4\}\), the terms of \([Q^n]\Eis{k}{\one,\chi}\) with \(\delta\) even are even and those with \(17\mid\delta\) vanish, while the others are odd. Hence
\[
 [Q^n]\Eis{k}{\one,\chi}\equiv\#\{\delta\mid n:\ \delta\text{ odd},\ 17\nmid\delta\}\pmod2 .
\]

(i) Let \(h_4=\Eis{4}{\one,\chi}(z)-\Eis{4}{\one,\chi}(2z)\). Its constant term is \(82-82=0\). For even \(n\), the odd divisors of \(n\) and of \(n/2\) coincide, so \([Q^n]h_4\) is even. For odd \(n\), \([Q^n]h_4\) has the parity of the number of divisors of the \(17\)-free part \(n'\) of \(n\), which is odd exactly when \(n'\) is a square. For \(n\le18\) the coefficient is therefore odd exactly at \(n\in\{1,9,17\}\). The coefficients of \(f\) through \(Q^{18}\) lie in \(\Z+2i\Z\) \cite[(1.15)]{CdOEV}, \cite{LMFDB}, and by Appendix~\ref{app:modular} their real parts are odd exactly at \(n\in\{1,9,17\}\). Since \(2\Z[i]\subset(1+i)\), the coefficients of \(f-h_4\) lie in \((1+i)\) for \(0\le n\le18\), and Lemma~\ref{lem:sturm} with \(k=4\) and \(\mathfrak l=(1+i)\) gives (i).

(ii) The constant term of \(\Eis{2}{\one,\chi}\) is \(-2\in(\sqrt{-2})\). For \(1\le n\le9\), \([Q^n]\Eis{2}{\one,\chi}\) is odd exactly for \(n\in\{1,2,4,8,9\}\), by the parity formula. The coefficients of \(g\) through \(Q^{9}\) lie in \(\Z+2\sqrt{-2}\,\Z\) \cite[(1.14)]{CdOEV}, \cite{LMFDB}, with real parts odd exactly at \(n\in\{1,2,4,8,9\}\) (Appendix~\ref{app:modular}). Lemma~\ref{lem:sturm} with \(k=2\) and \(\mathfrak l=(\sqrt{-2})\) gives (ii).

(iii) For a prime \(p\nmid34\), \([Q^p]h_4=1+\chi(p)p^3\) and \([Q^p]\Eis{2}{\one,\chi}=1+\chi(p)p\) are even. Hence \(a_p(f)\in(1+i)\) and \(a_p(g)\in(\sqrt{-2})\) by (i) and (ii). By \eqref{eq:heckepoly} the traces of \(\rho_{f,2}(\Fr_p)\) and \(\rho_{g,2}(\Fr_p)\) lie in the maximal ideal of \(L_2\) for every odd \(p\ne17\). The union of their conjugacy classes is dense in \(G_\Q\) by Chebotarev. The reduction of the trace is a continuous class function and thus vanishes on \(G_\Q\).
\end{proof}

By \eqref{eq:heckepoly}, the determinants of \(\rho_{f,2}|_{G_F}\) and \(\rho_{g,2}|_{G_F}\) are \(\Q_2(-3)\) and \(\Q_2(-1)\), whose values are \(\equiv1\) modulo the maximal ideal of \(L_2\), as are those of the geometric representations.

\subsection{Recovering exact coefficients at split primes}\label{subsec:exact}

The Hecke eigenvalues at split primes are rational, and the real projections of \(f\) and of \(g\) times \(E_2^{(2)}\) are explicit linear combinations of products of Eisenstein series.

For a newform \(h\) put \(\bar h=\sum_n\overline{[Q^n]h}\,Q^n\), and let
\[
 f^+=\tfrac12(f+\bar f),\qquad g^+=\tfrac12(g+\bar g).
\]
Order the following sixteen forms of \(\mathcal M_4(\Gamma_0(34),\chi)\) as \(\Psi_1,\dots,\Psi_{16}\):
\begin{equation}\label{eq:formbasis}
\begin{split}
 &\Eis{4}{\one,\chi},\ \Eis{4}{\one,\chi}(2z),\ \Eis{4}{\chi,\one},\ \Eis{4}{\chi,\one}(2z),\\
 &h\cdot E_2^{(m)}\quad\bigl(h=\Eis{2}{\one,\chi},\ \Eis{2}{\one,\chi}(2z),\ \Eis{2}{\chi,\one},\ \Eis{2}{\chi,\one}(2z);\ m=2,17,34\bigr),
\end{split}
\end{equation}
where in the last twelve forms \(h\) is the outer index and \(m\) the inner one.

\begin{prop}\label{prop:exact}
Let \(f^+\) and \(g^+\) denote the coefficientwise real parts defined above.
\begin{enumerate}
\item[(i)] \(f^+\in\mathcal S_4(\Gamma_0(34),\chi)\) and \(g^+\in\mathcal S_2(\Gamma_0(34),\chi)\) have rational coefficients.
\item[(ii)] For a prime \(p\nmid34\), \(\overline{a_p(h)}=\chi(p)a_p(h)\) for \(h\in\{f,g\}\). In particular \(a_p(f)=a_p(f^+)\in\Z\) and \(a_p(g)=a_p(g^+)\in\Z\) if \(p\) splits in \(F\), and \(a_p(f),a_p(g)\) are purely imaginary if \(p\) is inert in \(F\).
\item[(iii)] With the rational coordinates \((\vartheta_i)\) and \((\vartheta'_i)\) of Appendix~\textup{\ref{app:modular}},
\[
 f^+=\sum_{i=1}^{16}\vartheta_i\Psi_i,\qquad g^+E_2^{(2)}=\sum_{i=1}^{16}\vartheta'_i\Psi_i,
\]
as identities of modular forms. Consequently every coefficient of \(f^+\) and of \(g^+\) is determined by divisor sums.
\end{enumerate}
\end{prop}

\begin{proof}
(i) For a cusp form \(h\), coefficientwise conjugation is \(h^{\mathrm c}(z)=\overline{h(-\bar z)}\). Reflection sends \(\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\) to \(\left(\begin{smallmatrix}a&-b\\-c&d\end{smallmatrix}\right)\), preserves \(\Gamma_0(34)\) and permutes its cusps. The transformation law therefore puts \(h^{\mathrm c}\) in \(\mathcal S_k(\Gamma_0(34),\bar\chi)\), and \(\bar\chi=\chi\). Hence \(f^+\) and \(g^+\) lie in the stated spaces. Their coefficients are the real parts of elements of \(\Q(i)\) and \(\Q(\sqrt{-2})\), which are rational.

(ii) On \(\mathcal S_k(\Gamma_0(34),\chi)\), the adjoint of the Hecke operator \(T_p\) for the Petersson inner product is \(\bar\chi(p)T_p\) for \(p\nmid34\) \cite[Theorem~5.5.3]{DS}. For the eigenform \(h\),
\[
 \overline{a_p(h)}\langle h,h\rangle=\langle h,T_ph\rangle=\langle\bar\chi(p)T_ph,h\rangle=\bar\chi(p)a_p(h)\langle h,h\rangle ,
\]
and \(\bar\chi(p)=\chi(p)=\pm1\). If \(p\) splits in \(F\), then \(\chi(p)=1\), so \(a_p(h)\) is real and lies in \(\Q\), indeed in \(\Z\) as an algebraic integer, and it equals the coefficient of \(h^+\). If \(p\) is inert, \(\chi(p)=-1\) and \(a_p(h)\) is purely imaginary.

(iii) The forms \(\Psi_i\) lie in \(\mathcal M_4(\Gamma_0(34),\chi)\): for the last twelve, \(\Eis{2}{\one,\chi}(2z)\) and \(\Eis{2}{\chi,\one}(2z)\) have level \(34\) and character \(\chi\), and \(E_2^{(m)}\) has level \(m\mid34\) and trivial character. The form \(g^+E_2^{(2)}\) lies in \(\mathcal M_4(\Gamma_0(34),\chi)\) for the same reason. Their coefficients in degrees \(0,\dots,18\) are computed from the divisor sums and the convolution of \(Q\)-expansions. The exact elimination of Appendix~\ref{app:modular} shows that the \(19\times16\) coefficient matrix has rank \(16\), and that both target columns, built from the initial expansions of \(f\) and \(g\) in Appendix~\ref{app:modular}, are the stated combinations in all nineteen degrees. The difference of either side is a form in \(\mathcal M_4(\Gamma_0(34),\chi)\) with rational coefficients vanishing through degree \(18\), and it is zero by Lemma~\ref{lem:sturm} with \(\mathfrak l=0\) after clearing denominators. Indeed the coefficients of \(f^+,g^+\) are integers, since the respective coefficient rings lie in \(\mathbb Z[i]\) and \(\mathbb Z[\sqrt{-2}]\). All \(\Psi_i\) are integral by the displayed divisor sums, and the two coordinate columns have common denominators \(42432\) and \(272\), respectively. For \(g^+\), the constant term of \(E_2^{(2)}\) is \(-1\), so \(E_2^{(2)}\) is invertible in \(\Q[[Q]]\) and the coefficients \(g^+_n\) of \(g^+\) are determined recursively from \(C_n=[Q^n](g^+E_2^{(2)})\) by
\[
 g^+_n=-\Bigl(C_n-\sum_{j=1}^{n}[Q^j]E_2^{(2)}\;g^+_{n-j}\Bigr).
\]
All steps use only divisor sums and the initial expansions, independently of the point counts.
\end{proof}

\section{The exact comparison and all coefficient primes}\label{sec:comparison}

The comparison is now completed. Lemma~\ref{lem:compat} shows that the geometric characteristic polynomials are rational and independent of \(\ell\); Proposition~\ref{prop:livne} proves the two isomorphisms at \(\ell=2\) for \(\varphi_+\); Proposition~\ref{prop:allell} extends them to every \(\ell\) and to \(\varphi_-\), and Theorem~\ref{thm:A} follows.

\begin{lem}\label{lem:compat}
Let \(\varphi\in\{\varphi_\pm\}\), let \(\ell\) be a prime, and let \(v\) be a finite place of \(F\) not above \(2\ell\). Then
\[
 \det\bigl(1-T\Fr_v\mid U_{\ell,\varphi}\bigr)=1-a_v(U)T+q_v^3T^2,\qquad
 \det\bigl(1-T\Fr_v\mid H^1(C_c)\bigr)=1-a_v(C)T+q_vT^2,
\]
with \(a_v(U),a_v(C)\in\Z\) given by Proposition~\textup{\ref{prop:trace}}; in particular these polynomials have rational coefficients independent of \(\ell\).
\end{lem}

\begin{proof}
By Proposition~\ref{prop:residual-geom}(ii) the traces are \(a_v(U)\) and \(a_v(C)\), which are integers defined by point counts and do not depend on \(\ell\). The determinant of \(\Fr_v\) is \(q_v^3\) on \(U_{\ell,\varphi}\), by Proposition~\ref{prop:planes}(ii), and \(q_v\) on \(H^1(C_c)\), by the Weil pairing. A two-dimensional characteristic polynomial is determined by the trace and the determinant.
\end{proof}

\begin{prop}\label{prop:livne}
There are \(G_F\)-equivariant isomorphisms
\[
 U_{2,\varphi_+}\otimes_{\Q_2}L_2\simeq\rho_{f,2}|_{G_F},\qquad
 H^1_{\et}(C_{c_+,\overline F},\Q_2)\otimes_{\Q_2}L_2\simeq\rho_{g,2}|_{G_F}.
\]
\end{prop}

\begin{proof}
We verify the hypotheses of (L) for both pairs, with \(K=F\), \(E=L_2\) and the set \(S\) of Section~\ref{subsec:criterion}. Each representation preserves a lattice over \(\mathcal O_{L_2}\): the image of the compact Galois group has bounded orbit on a basis, so the span of this orbit is a stable full lattice. All traces and determinants are integral and their reductions are independent of the chosen lattice. Both members of each pair are unramified outside \(S\), and their determinants agree as characters of \(G_F\) (Section~\ref{subsec:criterion}). The residual traces vanish by Proposition~\ref{prop:residual-geom}(iii) and Proposition~\ref{prop:residual-mod}(iii). Let \(T\) be the set of the \(32\) degree-one primes \(\mathfrak p=(p,d-r)\) of Appendix~\ref{app:data}; by Lemma~\ref{lem:kummer} and the column of Frobenius vectors, the image of \(T\) is all of \(\Gal(F_S/F)\), which is non-cubic. For \(\mathfrak p\in T\), the trace of \(\Fr_{\mathfrak p}\) on \(U_{2,\varphi_+}\) is \(a_{\mathfrak p}(U)\) and on \(H^1(C_{c_+})\) it is \(a_{\mathfrak p}(C)\) (Proposition~\ref{prop:residual-geom}(ii)); both are evaluated by \eqref{eq:exacttraces} with \(c=33-8r\) and \(b_c=494-120r\) in \(\F_p\). On the modular side, \(\Tr\rho_{f,2}(\Fr_{\mathfrak p})=a_p(f)\) and \(\Tr\rho_{g,2}(\Fr_{\mathfrak p})=a_p(g)\), since \(\Fr_{\mathfrak p}\) maps to \(\Fr_p\) in \(G_\Q\); both are evaluated by Proposition~\ref{prop:exact}. The table of Appendix~\ref{app:data} gives
\[
 a_{\mathfrak p}(U)=a_p(f),\qquad a_{\mathfrak p}(C)=a_p(g)\qquad(\mathfrak p\in T).
\]
The determinants at \(\Fr_{\mathfrak p}\) are \(p^3\) and \(p\) on both sides. By (L), both pairs have isomorphic semisimplifications. The geometric members are absolutely irreducible by Corollary~\ref{cor:HT}. If a two-dimensional representation has the same semisimplification as an absolutely irreducible one, it has no stable line, so it is irreducible and equal to its semisimplification. This gives the two isomorphisms.
\end{proof}

\begin{prop}\label{prop:allell}
For \(\varphi\in\{\varphi_\pm\}\) and every prime \(\ell\) there are \(G_F\)-equivariant isomorphisms
\[
 U_{\ell,\varphi}\otimes_{\Q_\ell}L_\ell\simeq\rho_{f,\ell}|_{G_F},\qquad
 U^\perp_{\ell,\varphi}\otimes_{\Q_\ell}L_\ell\simeq\rho_{g,\ell}|_{G_F}(-1).
\]
\end{prop}

\begin{proof}
For a prime \(p\nmid34\) and a place \(v\mid p\) of \(F\) of residue degree \(\deg v\in\{1,2\}\), let \(\alpha_h,\beta_h\) be the roots of \(X^2-a_p(h)X+\chi(p)p^{k-1}\) for \(h\in\{f,g\}\) of weight \(k\), and put
\[
 P_{h,v}(T)=\bigl(1-\alpha_h^{\deg v}T\bigr)\bigl(1-\beta_h^{\deg v}T\bigr).
\]
Since \(\Fr_v\) maps to \(\Fr_p^{\deg v}\) in \(G_\Q\), \eqref{eq:heckepoly} gives \(\det(1-T\rho_{h,\ell}(\Fr_v))=P_{h,v}(T)\) for every \(\ell\ne p\), where the coefficients of \(P_{h,v}\) are elements of \(\Q(i)\) or \(\Q(\sqrt{-2})\) embedded in \(L_\ell\). Explicitly, the linear coefficient of \(P_{h,v}\) is \(-a_p(h)\) if \(\deg v=1\), and \(-(a_p(h)^2-2\chi(p)p^{k-1})=-(a_p(h)^2+2p^{k-1})\) if \(\deg v=2\).

\emph{Step 1: the fiber \(\varphi_+\) at \(\ell=2\).} Let \(v\nmid34\). By Proposition~\ref{prop:livne} and Lemma~\ref{lem:compat} with \(\ell=2\),
\[
 1-a_v(U)T+q_v^3T^2=P_{f,v}(T),\qquad 1-a_v(C)T+q_vT^2=P_{g,v}(T)
\]
as polynomials over \(L_2\). The left sides have integer coefficients and the right sides have coefficients in a number field embedded in \(L_2\); since the embedding is injective, both identities hold as identities of polynomials over that number field.

\emph{Step 2: the fiber \(\varphi_+\) at every \(\ell\).} Let \(\ell\) be arbitrary and \(v\nmid34\ell\). By Lemma~\ref{lem:compat} and Step~1, \(\det(1-T\Fr_v\mid U_{\ell,\varphi_+})=P_{f,v}(T)=\det(1-T\rho_{f,\ell}(\Fr_v))\), and similarly for \(H^1(C_{c_+})\) and \(\rho_{g,\ell}\). The union of the conjugacy classes of the Frobenius elements at these places is dense in \(G_F\) by Chebotarev, and traces are continuous class functions, so the traces of \(U_{\ell,\varphi_+}\otimes L_\ell\) and \(\rho_{f,\ell}|_{G_F}\) agree on all of \(G_F\). By the Brauer--Nesbitt theorem in characteristic zero, the two representations have isomorphic semisimplifications. Since \(U_{\ell,\varphi_+}\) is absolutely irreducible (Corollary~\ref{cor:HT}), they are isomorphic. The same argument gives \(H^1(C_{c_+})\otimes L_\ell\simeq\rho_{g,\ell}|_{G_F}\).

\emph{Step 3: the fiber \(\varphi_-\).} The model \(\mathcal X\) for \(\varphi_-\) is the conjugate by \(\tau\) of the model for \(\varphi_+\), because its equations have coefficients in \(\Z[c]\) and \(\tau(c_+)=c_-\); likewise \(C_{c_-}\) is the conjugate of \(C_{c_+}\). For a place \(v\nmid2\), the automorphism \(\tau\) induces an isomorphism \(\kappa(v)\simeq\kappa(\tau v)\) under which the reduction of the \(\varphi_-\)-model at \(v\) corresponds to the reduction of the \(\varphi_+\)-model at \(\tau v\), and similarly for the curves and for all finite extensions of the residue fields. Hence \(a_v(U)\) and \(a_v(C)\) for \(\varphi_-\) equal \(a_{\tau v}(U)\) and \(a_{\tau v}(C)\) for \(\varphi_+\). The polynomials \(P_{h,v}\) depend only on \(p\) and \(\deg v\), so \(P_{h,v}=P_{h,\tau v}\). Step~1 for \(\varphi_+\) at \(\tau v\) and Lemma~\ref{lem:compat} for \(\varphi_-\) therefore give \(\det(1-T\Fr_v\mid U_{\ell,\varphi_-})=P_{f,v}(T)\) and \(\det(1-T\Fr_v\mid H^1(C_{c_-}))=P_{g,v}(T)\) for every \(\ell\) and every \(v\nmid34\ell\). The argument of Step~2 applies.

\emph{Step 4: the elliptic plane.} By Theorem~\ref{thm:B}, \(U^\perp_{\ell,\varphi}\simeq H^1(C_c)(-1)\), so \(U^\perp_{\ell,\varphi}\otimes L_\ell\simeq\rho_{g,\ell}|_{G_F}(-1)\) by Steps~2 and~3.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let \(\varphi\in\{\varphi_\pm\}\) and let \(\ell\) be a prime. By Lemma~\ref{lem:S5}(iii), \(\varpi^*\) identifies \(H^3_{\et}(Y_{\varphi,\overline F},\Q_\ell)\) with \(\HY\), \(G_F\)-equivariantly and up to the factor \(10\) in the pairing, which does not change orthogonality. By Proposition~\ref{prop:planes}(ii), \(\HY=U_\ell\oplus U^\perp_\ell\) with orthogonal \(G_F\)-stable planes over \(\Q_\ell\), and by Proposition~\ref{prop:allell} these planes become isomorphic to \(\rho_{f,\ell}|_{G_F}\) and \(\rho_{g,\ell}|_{G_F}(-1)\) over \(L_\ell\). Absolute irreducibility and the Hodge--Tate weights are Corollary~\ref{cor:HT}. Since both sides are semisimple, the isomorphism holds in particular for the semisimplification, which is Conjecture~1.2 of \cite{Dummigan}.
\end{proof}

\section{Euler factors at split and inert primes}\label{sec:euler}

The isomorphism of Theorem~\ref{thm:A} determines the Euler factors of \(H^3(Y_\varphi)\). We record them at the places not dividing \(34\), where they are explicit, and compare them with direct point counts at the inert primes \(3,5,7\).

\begin{rem}\label{rem:padic}
The construction gives the two Hodge--Tate planes at every place above a coefficient prime. A separate comparison of a Dwork crystal with proper cohomology would be needed to identify a canonical \(p\)-adic lift of the unit-root part on an arbitrary ordinary disk. The modularity statement concerns only the two quadratic fibers and their proper cohomology, and it requires no local ordinarity hypothesis.
\end{rem}

\begin{cor}\label{cor:euler}
Let \(\varphi\in\{\varphi_\pm\}\), let \(v\) be a place of \(F\) above a prime \(p\nmid34\), choose a coefficient prime \(\ell\ne p\), and put \(q_v=p^{\deg v}\). With the notation of the proof of Proposition~\textup{\ref{prop:allell}},
\[
 \det\bigl(1-T\Fr_v\mid H^3(Y_\varphi)\bigr)
 =\bigl(1-(\alpha_f^{\deg v}+\beta_f^{\deg v})T+q_v^3T^2\bigr)
 \bigl(1-q_v(\alpha_g^{\deg v}+\beta_g^{\deg v})T+q_v^3T^2\bigr).
\]
At a split prime the two linear coefficients are \(-a_p(f)\) and \(-p\,a_p(g)\), with \(a_p(f),a_p(g)\in\Z\). At an inert prime they are \(-(a_p(f)^2+2p^3)\) and \(-p^2(a_p(g)^2+2p)\), which are rational because \(a_p(f)\) and \(a_p(g)\) are purely imaginary. The factors are the same for both fibers, and at every finite place of \(F\) the local \(L\)-factor of \(H^3(Y_\varphi)\) equals that of \(\rho_f|_{G_F}\oplus\rho_g|_{G_F}(-1)\).
\end{cor}

\begin{proof}
By Theorem~\ref{thm:A} and the proof of Proposition~\ref{prop:allell}, the characteristic polynomial of \(\Fr_v\) is \(P_{f,v}(T)\) times the characteristic polynomial of \(\Fr_v\) on \(\rho_g(-1)\). The Tate twist multiplies the eigenvalues by \(q_v\), which gives the second factor. The determinants are \((\chi(p)p^3)^{\deg v}=q_v^3\) and \(q_v^2(\chi(p)p)^{\deg v}=q_v^3\), because \(\chi(p)^{\deg v}=1\) in both cases. For \(\deg v=2\), \(\alpha^2+\beta^2=(\alpha+\beta)^2-2\alpha\beta\) with \(\alpha\beta=\chi(p)p^{k-1}=-p^{k-1}\). Proposition~\ref{prop:exact}(ii) gives the rationality. At an arbitrary finite place \(v\), write \(P_v(V,T)=\det(1-T\Fr_v\mid V^{I_v})\) for a coefficient prime \(\ell\ne\operatorname{char}\kappa(v)\). The local \(L\)-factor is \(P_v(V,q_v^{-s})^{-1}\), and the isomorphism of Theorem~\ref{thm:A} for such an \(\ell\) identifies the inertia invariants and the Frobenius action on both sides.
\end{proof}

As a check independent of the comparison, direct computation in \(\F_p[d]/(d^2-17)\) with the formulas of Proposition~\ref{prop:trace} over \(\F_{p^2}\) gives, for \(\varphi=\varphi_+\),
\[
 \begin{array}{r|rrr}
 p & a_v(X) & a_v(C) & a_v(U)\\
 \hline
 3&-40&-2&50\\
 5&436&2&186\\
 7&2960&14&-470
 \end{array}
\]
These agree with Corollary~\ref{cor:euler}. With \(a_3(f)=2i\), \(a_5(f)=8i\), \(a_7(f)=34i\) and \(a_3(g)=-a_5(g)=2\sqrt{-2}\) \cite{LMFDB}, one has \(a_v(U)=a_p(f)^2+2p^3\) for \(p=3,5,7\) and \(a_v(C)=a_p(g)^2+2p\) for \(p=3,5\); at \(p=7\) the value \(a_v(C)=14\) corresponds to \(a_7(g)=0\).

At the unique place \(v\mid17\), both fibers reduce to \(c=16\), \(b_c=1\) over \(\F_{17}\). This place has good reduction over \(F\) by Lemma~\ref{lem:model}. Direct enumeration of \((x_2,x_3,x_4,x_5)\in(\F_{17}^\times)^4\), with \(x_1=1\), yields 4010 torus points. Proposition~\ref{prop:boundary} gives 15150 resolved boundary points. Thus \(a_v(X)=-476\). The equation of \(C_c\) gives 24 points including infinity, hence \(a_v(C)=-6\) and \(a_v(U)=-476-5\cdot17(-6)=34\). The geometric Euler polynomial in this ramified residue characteristic is
\[
 P_v(H^3(Y_\varphi),T)=(1-34T+4913T^2)(1+102T+4913T^2).
\]
This uses the local geometry over \(F\) and Theorem~\ref{thm:B}. Formula~\eqref{eq:heckepoly} over \(\Q\) applies only away from the level and the coefficient prime. As a consistency check, \(a_{17}(f)+\overline{a_{17}(f)}=34\) and \(a_{17}(g)+\overline{a_{17}(g)}=-6\), with \(a_{17}(f)=17-68i\) and \(a_{17}(g)=-3+2\sqrt{-2}\) (Appendix~\ref{app:modular}). These are the traces predicted by Theorem~\ref{thm:A} and local--global compatibility at \(17\): there the local representations of \(f\) and \(g\) are principal series in which one character is unramified and the other is \(\chi\) times an unramified character, and \(\chi\) is trivial on \(G_F\).

\appendix

\section{Frobenius certificates}\label{app:data}

The table lists, for each of the \(32\) vectors of \(\Gal(F_S/F)\simeq\F_2^5\), a degree-one prime of \(F\) with that Frobenius vector, together with the geometric and modular traces at that prime. The rows use \(\varphi_+=33+8d\). In each row \(r\) is the image of \(d\) in the residue field of \((p,d-r)\), and the vector is written in the order \eqref{eq:kummer}. The column \(\Sigma_p\) is the sum \eqref{eq:sp} at \(c=33-8r\). The columns \(a_{\mathfrak p}(U)\) and \(a_{\mathfrak p}(C)\) are evaluated by \eqref{eq:exacttraces}, and the columns \(a_p(f)\) and \(a_p(g)\) by Proposition~\ref{prop:exact}; the last column records the equality \(a_{\mathfrak p}(C)=a_p(g)\). A star marks a row of the independent non-cubic subset described below. The same columns, together with the residue of \(c\) and \(a_{\mathfrak p}(X)\), are in the file \texttt{frobenius.csv} of the companion archive.

\small
\begin{longtable}{@{}l@{\enspace}crrrrrr@{}}
\toprule
Vector & & \(p\) & \(r\) & \(\Sigma_p\) & \(a_{\mathfrak p}(U)\) & \(a_p(f)\) & \(a_{\mathfrak p}(C)=a_p(g)\)\\
\midrule
\endfirsthead
\toprule
Vector & & \(p\) & \(r\) & \(\Sigma_p\) & \(a_{\mathfrak p}(U)\) & \(a_p(f)\) & \(a_{\mathfrak p}(C)=a_p(g)\)\\
\midrule
\endhead
\bottomrule
\endfoot
\labelshape{00000} &  & 1361 & 302 & -79548 & -48398 & -48398 & 18 \\
\labelshape{00001} &  & 569 & 135 & 14932 & -150 & -150 & -6 \\
\labelshape{00010} & \(\ast\) & 149 & 100 & -4068 & -1010 & -1010 & 6 \\
\labelshape{00011} & \(\ast\) & 53 & 21 & -2132 & 318 & 318 & 6 \\
\labelshape{00100} & \(\ast\) & 149 & 49 & -4068 & -1010 & -1010 & 6 \\
\labelshape{00101} & \(\ast\) & 53 & 32 & -2132 & 318 & 318 & 6 \\
\labelshape{00110} &  & 353 & 82 & 1628 & 7538 & 7538 & -6 \\
\labelshape{00111} & \(\ast\) & 281 & 110 & -25908 & -518 & -518 & 18 \\
\labelshape{01000} &  & 433 & 59 & -42672 & 10618 & 10618 & 14 \\
\labelshape{01001} & \(\ast\) & 89 & 27 & -2688 & -350 & -350 & 6 \\
\labelshape{01010} &  & 229 & 186 & 19032 & 5230 & 5230 & -22 \\
\labelshape{01011} & \(\ast\) & 13 & 2 & -152 & -42 & -42 & 2 \\
\labelshape{01100} & \(\ast\) & 229 & 43 & 19032 & 5230 & 5230 & -22 \\
\labelshape{01101} & \(\ast\) & 13 & 11 & -152 & -42 & -42 & 2 \\
\labelshape{01110} & \(\ast\) & 257 & 70 & -4104 & -4646 & -4646 & 6 \\
\labelshape{01111} & \(\ast\) & 137 & 47 & 9816 & 1954 & 1954 & -18 \\
\labelshape{10000} & \(\ast\) & 103 & 29 & -4552 & 8 & 8 & 8 \\
\labelshape{10001} & \(\ast\) & 127 & 12 & 10856 & -1216 & -1216 & -16 \\
\labelshape{10010} & \(\ast\) & 67 & 33 & 1736 & -676 & -676 & -4 \\
\labelshape{10011} & \(\ast\) & 19 & 13 & 232 & 60 & 60 & -4 \\
\labelshape{10100} &  & 307 & 289 & -28424 & -3516 & -3516 & 20 \\
\labelshape{10101} & \(\ast\) & 43 & 19 & 168 & 508 & 508 & -4 \\
\labelshape{10110} & \(\ast\) & 47 & 8 & -64 & -136 & -136 & 0 \\
\labelshape{10111} & \(\ast\) & 223 & 54 & 17648 & -712 & -712 & -16 \\
\labelshape{11000} & \(\ast\) & 127 & 115 & 10856 & -1216 & -1216 & -16 \\
\labelshape{11001} & \(\ast\) & 103 & 74 & -4552 & 8 & 8 & 8 \\
\labelshape{11010} & \(\ast\) & 43 & 24 & 168 & 508 & 508 & -4 \\
\labelshape{11011} &  & 307 & 18 & -28424 & -3516 & -3516 & 20 \\
\labelshape{11100} & \(\ast\) & 19 & 6 & 232 & 60 & 60 & -4 \\
\labelshape{11101} & \(\ast\) & 67 & 34 & 1736 & -676 & -676 & -4 \\
\labelshape{11110} & \(\ast\) & 223 & 169 & 17648 & -712 & -712 & -16 \\
\labelshape{11111} & \(\ast\) & 47 & 39 & -64 & -136 & -136 & 0 \\
\end{longtable}
\normalsize

The full set of \(32\) rows is the whole group and therefore non-cubic. As an additional check on the size of the test set, note that the homogeneous cubic functions on \(\F_2^5\) are spanned by the \(5+10+10=25\) squarefree monomials of degrees \(1\), \(2\) and \(3\): reduction as functions uses \(x_i^2=x_i\), so the classes of these monomials form a basis, and every squarefree monomial of degree at most three is represented by a homogeneous cubic, obtained by raising one exponent. A set is non-cubic exactly when the evaluation of these \(25\) monomials on it has rank \(25\) over \(\F_2\). Sorting the rows by \((p,r)\) and retaining a row whenever its vector of monomial values increases the binary rank gives the \(25\) starred rows, whose largest norm is \(281\).

For the point count, the program precomputes the quadratic character and the inverse of every nonzero element of \(\F_p\). The sum \eqref{eq:sp} is symmetric in \(x_2,x_3,x_4\), so it runs over the triples with \(x_2\le x_3\le x_4\) among the representatives \(1,\dots,p-1\), with multiplicity \(1\) if all entries agree, \(3\) if exactly two agree and \(6\) if all differ, and accumulates the weighted sum in signed \(64\)-bit integers.

\section{Modular coefficient data}\label{app:modular}

The initial expansions used in Section~\ref{sec:forms} and the exact coordinates of Proposition~\ref{prop:exact}(iii) are recorded below. The coefficients of \(f^+\) and \(g^+\) in degrees \(0,\dots,18\) are
\[
 \begin{split}
 f^+\colon\;&
 (0,1,-2,0,4,0,0,0,-8,23,0,0,0,-42,0,-16,16,17,-46),\\
 g^+\colon\;&
 (0,1,-1,0,1,0,0,0,-1,-5,0,0,0,2,0,8,1,-3,5).
 \end{split}
\]
They are the real parts of the expansions \cite[(1.14)--(1.15)]{CdOEV}, which agree with the LMFDB \cite{LMFDB}. The imaginary parts are multiples of \(2i\) for \(f\) and of \(2\sqrt{-2}\) for \(g\) in the same range; for instance \(a_3(f)=2i\), \(a_5(f)=8i\), \(a_7(f)=34i\), \(a_{17}(f)=17-68i\) in this embedding by \cite[(1.15)]{CdOEV}, and \(a_3(g)=2\sqrt{-2}\), \(a_5(g)=-2\sqrt{-2}\), \(a_{17}(g)=-3+2\sqrt{-2}\). Hence the same lists serve for the residual congruences of Proposition~\ref{prop:residual-mod}.

In the order \eqref{eq:formbasis} the rational coordinates are as follows; the second column gives \(f^+\) and the third gives \(g^+E_2^{(2)}\).
\begin{center}
\small
\begin{tabular}{rrr}
\toprule
\(i\) & \(\vartheta_i\) & \(\vartheta'_i\)\\
\midrule
1 & \(-1/78\) & \(-2\)\\
2 & \(-2/39\) & \(8\)\\
3 & \(17/39\) & \(221/2\)\\
4 & \(68/39\) & \(-442\)\\
5 & \(-275/2496\) & \(-3/16\)\\
6 & \(125/544\) & \(1269/272\)\\
7 & \(-10685/42432\) & \(-1949/272\)\\
8 & \(55/208\) & \(-43/8\)\\
9 & \(-10685/21216\) & \(1949/136\)\\
10 & \(125/272\) & \(-1269/136\)\\
11 & \(305/2496\) & \(291/16\)\\
12 & \(-175/416\) & \(-201/16\)\\
13 & \(1135/2496\) & \(149/16\)\\
14 & \(-5/16\) & \(239/8\)\\
15 & \(1135/1248\) & \(-149/8\)\\
16 & \(-175/208\) & \(201/8\)\\
\bottomrule
\end{tabular}
\end{center}
The determinant of the square minor with Fourier indices \(0,1,\ldots,15\) and columns in the displayed order is \(-2^{68}3^{12}\cdot13\cdot17^5\). Each row of the coefficient matrix is given by the divisor sums and the convolutions of Section~\ref{sec:forms}, so both coordinate vectors can be checked by multiplication over \(\Q\). The verification program regenerates them by fractional Gaussian elimination, finds sixteen pivots among the nineteen rows and checks that the three remaining rows are satisfied. This establishes existence and uniqueness of the coordinates within the span of the sixteen forms.

\section{Inputs and verification}\label{app:inputs}

The provenance of the inputs and the contents of the companion archive are as follows.

The toric model, the Hodge numbers of the small resolution, the intersection numbers of the ruled surfaces and the Frobenius action on the second cohomology come from Hulek and Verrill \cite[Definition~3.18, Lemma~3.16, \S3.2.5, Proposition~4.8, Lemmas~5.8--5.10, Corollary~5.11 and Proposition~6.1]{HV}, and the identification of the quotient with the threefold of the conjecture from Dummigan \cite[\S2 and Remark~4.8]{Dummigan}. The local model, the nodes, the group actions and the boundary counts for the two quadratic fibers are proved in Sections~\ref{sec:models} and~\ref{sec:counts}. The family over \(\Xi\), the equivariant Kodaira--Spencer isomorphism and the rank-four subvariation with its monodromy enter only through (X1)--(X3) \cite[\S\S3.1--3.4, Proposition~5.4.1 and Appendix~D]{XW}. Xiao and Wu construct the arithmetic local systems on the whole curve \cite[Lemma~7.2.1 and (7.6)]{XW}. Section~\ref{sec:planes} gives the argument over each \(\Q_\ell\) and carries out the specialization and intersection in both fibers. The equality of the traces uses the initial \(Q\)-expansions of \cite{CdOEV,LMFDB} and the exact computations of Appendices~\ref{app:data} and~\ref{app:modular}. The passage from the finite test to all coefficient primes uses the criterion of Livné \cite{Livne} and the Chebotarev and Brauer--Nesbitt theorems.

The companion archive \cite{Zenodo}, deposited at \href{https://doi.org/10.5281/zenodo.25103136}{doi:10.5281/zenodo.25103136}, contains the following programs; all computations are exact.
\begin{enumerate}
\item[(a)] \texttt{verify.py} (Python standard library, with the C++17 program \texttt{count.cpp}) regenerates Appendix~\ref{app:data} and the file \texttt{frobenius.csv}: it finds one degree-one prime for each Frobenius vector, evaluates \eqref{eq:exacttraces}, solves the linear systems of Appendix~\ref{app:modular}, computes the modular coefficients and asserts every equality. It also checks the residual parities, the binary rank \(25\), the boundary sums of Proposition~\ref{prop:boundary} at \(p=3,11,13,19,53\) by enumerating ordered set partitions, and the torus count of Proposition~\ref{prop:torus} at both roots for \(p=13\) and \(p=19\) by direct enumeration of the four-dimensional torus.
\item[(b)] \texttt{inert.py} computes \(a_v(X)\), \(a_v(C)\) and \(a_v(U)\) over \(\F_{p^2}\) for \(p=3,5,7\) and compares them with the squares of the Hecke eigenvalues, as in Section~\ref{sec:euler}.
\item[(c)] \texttt{independent\_checks.py} enumerates the nodal closure chart by chart over \(\F_7\), \(\F_{11}\), \(\F_{13}\) and \(\F_{19}\), counts its points and its singular points, and checks the algebraic identities of Sections~\ref{sec:models}--\ref{sec:elliptic}: the chart identities, the Jacobian at a node, the Weierstrass model and its discriminant, the tangent computation \eqref{eq:average}, the generalized Bernoulli numbers and the parity of \(\det M\) for all sign patterns.
\item[(d)] The directory \texttt{audit/} contains separate tests of both trace columns at all 32 places, direct counts over quadratic residue fields and at \(17\) and \(17^2\), checks of the two Weierstrass changes of variables and an independent verification of both rational columns of Appendix~\ref{app:modular}. The separate C1 certificate appears in Section~\ref{subsec:independent-C1}. The directory also checks the operator identity C1b and the determinant, support-minor and Hessian identities used in C2 of \cite[\S5.1]{XW}.
\end{enumerate}

\subsection{An explicit primitive on the Cayley torus}
\label{subsec:independent-C1}
We give a certificate for the identity (5.4) of Xiao and Wu
\cite[\S5.1.1]{XW}, with the nonmonic operator printed in their (5.3), which we denote \(\mathcal L_\Xi\). Xiao and Wu write \(m\) for the parameter \(\mu\) of \(\Xi\), \(\Gamma\) for \(\Xi^\circ\) and \(f\) for the Cayley polynomial; to avoid clashes with the notation of the preceding sections we write \(\mu\), \(\Xi^\circ\) and \(\mathfrak h\), and we write \(\mathsf X_1,\dots,\mathsf X_5,\mathsf t\) for the coordinates of the Cayley torus (named \texttt{X1},\dots,\texttt{X5}, \texttt{t} in the data file). Set \(s=-64/(\mu-1)^2\), \(M=64\mu/(\mu-1)^2\),
\(a_1=\cdots=a_4=1\), \(a_5=M\), and
\[
 \mathfrak h=1+\sum_{i=1}^5\mathsf X_i+\mathsf t\left(-s+\sum_{i=1}^5a_i/\mathsf X_i\right).
\]
Let \(\mathcal E_i=\mathsf X_i\partial_{\mathsf X_i}\) for \(1\leq i\leq5\),
\(\mathcal E_6=\mathsf t\partial_{\mathsf t}\), and \(\omega_{\mathrm{Cay}}=d\log \mathsf X_1\wedge\cdots
\wedge d\log \mathsf X_5\wedge d\log \mathsf t\). The file
\texttt{primitive\_c1.csv} lists six functions
\(\mathfrak b_i=\sum_{j,\alpha}\mathfrak c_{ij\alpha}(\mu)\mathsf X_1^{\alpha_1}\cdots \mathsf X_5^{\alpha_5}\mathsf t^{\alpha_6}/\mathfrak h^j\), \(1\le i\le6\), where \(j\) is the pole order and \(\alpha\in\Z^6\). The entries for \(j=1,2,3,4,5\) number
\(1,28,78,176,204\), respectively. The monic least common denominator
of the coefficients \(\mathfrak c_{ij\alpha}\in\Q(\mu)\) is \((\mu-1)^8\), so each \(\mathfrak b_i\) is
regular on the complement of \(\mathfrak h=0\) in the Cayley torus over the
whole of \(\Xi^\circ\), that is, for \(\mu\ne0,1,9,25\).

For the construction, homogenize temporarily with \(\mathsf Z_i=\zeta_0\mathsf X_i\),
\(\mathsf Z'_i=\zeta_1/\mathsf X_i\), \(\mathsf t=\zeta_1/\zeta_0\) and
\(\mathfrak H=\zeta_0+\sum\mathsf Z_i-s\zeta_1+\sum a_i\mathsf Z'_i\), and work in the chart \(\zeta_0=1\) when
applying the Euler derivations. With \(\mathfrak g_i=\mathcal E_i\mathfrak h\) one has
\[
 \mathsf Z_i-a_i\mathsf Z'_i=\mathfrak g_i,\qquad
 \zeta_0+s\zeta_1=\mathfrak h-2\mathfrak g_6-\sum_{i=1}^5\mathfrak g_i,\qquad
 \mathsf Z_i^2+sa_i\zeta_1^2=\mathsf Z_i\mathfrak g_i+a_i\zeta_1(\zeta_0+s\zeta_1).
\]
These identities reduce a numerator of degree \(j\) to a sum of the monomials
\(\zeta_1^{\,j-|I|}\prod_{i\in I}\mathsf Z_i\), \(I\subseteq\{1,\dots,5\}\), and of multiples of \(\mathfrak h,\mathfrak g_1,\ldots,\mathfrak g_6\).
On the squarefree monomials one solves the linear relations obtained by multiplying
\(\sum \mathsf Z_i-s\zeta_1=\mathfrak g_6+\sum_{i=1}^5\mathfrak g_i\) by the squarefree monomials of degree \(j-1\). At each of the five pole orders the program
checks the resulting coefficients against every squarefree row.
For a numerator \(\mathfrak n\), the pole reduction and the recorded primitive follow from
\[
 \frac{\mathfrak n\,\mathfrak g_i}{\mathfrak h^j}
 =\frac{\mathcal E_i \mathfrak n}{(j-1)\mathfrak h^{j-1}}
   -\mathcal E_i\!\left(\frac{\mathfrak n}{(j-1)\mathfrak h^{j-1}}\right)\qquad (j\ge2).
\]
Differentiating \(\mathsf t/\mathfrak h^2\) with respect to \(\mu\) at fixed coordinates of the Cayley torus produces
poles of order at most six. Reducing from order six down to order two
leaves zero at order one.

The certificate can be checked without the reduction.
For an individual term put \(\mathfrak n=\mathfrak c_{ij\alpha}\mathsf X_1^{\alpha_1}\cdots \mathsf X_5^{\alpha_5}\mathsf t^{\alpha_6}\).
Use \(\mathcal E_i(\mathfrak n/\mathfrak h^j)=\alpha_i \mathfrak n/\mathfrak h^j-j\,\mathfrak n(\mathcal E_i \mathfrak h)/\mathfrak h^{j+1}\) and multiply
the proposed identity \(\mathcal L_\Xi(\mathsf t/\mathfrak h^2)=\sum_{i=1}^6\mathcal E_i\mathfrak b_i\) by \(\mathfrak h^6\). Every coefficient of the resulting
Laurent polynomial over \(\Q(\mu)\) is zero. This calculation is
implemented by \texttt{verify\_c1.py -{}-check primitive\_c1.csv}.
Consequently, the form \(\boldsymbol\beta=\sum_i \mathfrak b_i\,\iota_{\mathcal E_i}\omega_{\mathrm{Cay}}\) satisfies
\(d\boldsymbol\beta=\mathcal L_\Xi(\mathsf t/\mathfrak h^2)\omega_{\mathrm{Cay}}\), because \(d(\iota_{\mathcal E_i}\omega_{\mathrm{Cay}})=0\) and \(d\mathfrak b\wedge\iota_{\mathcal E_i}\omega_{\mathrm{Cay}}=(\mathcal E_i\mathfrak b)\omega_{\mathrm{Cay}}\). The compact Gysin
and residue comparison of Xiao and Wu \cite[\S4.2]{XW} carries this identity to
\(\mathcal L_\Xi(\nabla_\mu)\Omega=0\) in the compact family.

A second program reads the same file, recomputes the action of the operator
by Taylor expansion in the parameter, and clears denominators. Writing
\(\widetilde{\mathfrak h}=(\mu-1)^2\mathfrak h\), multiplication by \((\mu-1)^8 \widetilde{\mathfrak h}^6\) gives a Laurent
polynomial whose coefficients are polynomials in \(\mu\) of degree at most \(24\).
The program checks this bound and the exact vanishing of every coefficient at 25 distinct integer
values of \(\mu\), keeping all six coordinates of the Cayley torus as indeterminates. Polynomial
interpolation then gives the vanishing over \(\Q(\mu)\). The commands and the data
format are described in \texttt{README\_C1.md}.

\end{document}